\documentclass[a4paper,11pt]{article}
\usepackage[margin=26mm,top=27mm,bottom=27mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,graphicx,fancyhdr,array,tabularx}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,67,86}
\definecolor{soft}{RGB}{240,245,247}
\definecolor{accent}{RGB}{142,71,22}
\usepackage[pdfencoding=auto,colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Comparing two quark-mass fits in six-flavor Wilson QCD},pdfauthor={Luka Buttigan}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\Tr}{\operatorname{tr}}

\newcommand{\CC}{\mathbb C}

\newcommand{\ZZ}{\mathbb Z}

\newcommand{\cH}{\mathcal H}

\newcommand{\qsrc}[2]{\href{https://github.com/yang-mills-group/OpenAI-QCD-20261104/blob/53f81cafe5cb9cd18cd0d5b49b8364cce50a0fe7/proof/YM/#1.lean}{#2}}
\newcommand{\reviewlink}[2]{\href{https://github.com/yang-mills-group/QCD/blob/9b2971888b9d525431bdb398ae2cb3ac33bf28e5/#1}{#2}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\point}[1]{\begin{center}\setlength{\fboxsep}{10pt}\colorbox{soft}{\parbox{\dimexpr\linewidth-20pt\relax}{\color{ink}#1}}\end{center}}

\newcommand{\Lfit}{\mathsf L}
\newcommand{\Ufit}{\mathsf U}
\newcommand{\Ex}{\mathbb E}
\newcommand{\mhi}{\mathfrak h}

\newcommand{\mcal}{\mathcal B}
\newcommand{\Qm}{\mathcal Q}

\newcommand{\real}{\operatorname{Re}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\smalln}[1]{\texttt{\small\detokenize{#1}}}
\newcommand{\MSlink}[2]{\href{https://github.com/yang-mills-group/OpenAI-informal-20261115/blob/main/continuum-yang-mills-theory.pdf\#page=#1}{#2}}

\newcommand{\sh}{^{\sharp}}

\newcommand{\portal}{\href{https://doi.org/10.5281/zenodo.25464900}{\nolinkurl{10.5281/zenodo.25464900}}}
\newcommand{\dn}[1]{\smalln{#1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\bfseries\fontsize{19}{22}\selectfont
Comparing two quark-mass fits\\in six-flavor Wilson QCD\par}
\medskip
{\large Luka Buttigan\par}
\smallskip
\href{mailto:luka.buttigan@outlook.com}{\texttt{luka.buttigan@outlook.com}}
\end{center}

\begin{abstract}
A construction of six-flavor QCD measures fifteen coefficients,
one for each pair of flavors. It fits six masses by least squares.
A second prescription solves six of the pair equations exactly.
The two agree whenever the measured coefficients are exact sums
of masses. We show that an allowed choice of the Wilson construction
can give different answers in all six components. On the same
choice all nine unused equations have nonzero residuals.
The comparison uses the original axial currents and pseudoscalar
densities before the final changes of density units. We calculate
the mixed quadratic response to a mass splitting, including its
kinetic term and a bound on the gauge fluctuations. An elementary
congruence then treats all invertible lists of six pairs at once.
The argument uses intermediate estimates of the archived proof.
The analytic estimates in this paper are separate from the
accompanying Lean verification.
\end{abstract}

\section*{Why compare two fits?}

With exact pair sums, three measurements determine the masses
of three flavors. Measure pairs $12$, $13$ and $23$, add the first
two results, subtract the third and halve the answer. That is
the mass of flavor 1. Three further measurements involving
flavor 1 give the remaining three masses. In this procedure the
other nine possible measurements are predictions.

The Yang--Mills Group \cite{group,review} checked this algebra
and gave an example where a small change in one pair suffices to
change a least-squares fit without changing the six-equation
answer. The important question is whether such a difference can
arise from the actual equations of the theory. There might be a
reason, invisible in arbitrary tables of numbers, why these
equations give exact pair sums.

We compare the six-pair prescription recorded in the Part VI
review \cite[p.~8]{review} with the all-pairs loss in the archived
Lean construction \cite{archive}. The combined 1,147-page
manuscript \cite[p.~875]{combined} already uses that same
all-pairs loss. Our comparison concerns two estimators applied
to one set of readings. It identifies no inconsistency between
that manuscript and the formal target.

The units matter. In lattice studies, mass-dependent improvement
and normalization of Wilson bilinears with unequal quark masses
have been studied, for example, in \cite{bhatt,divitiis}. Here
the units are the ones fixed by a particular blocking and
calibration procedure. Our comparison survives the limit of
the cutoff at fixed reference data. It gives no determination
of conventional quark masses in GeV.

\paragraph{How to read the proof.}
The experiment and the arithmetic are in Sections 1 and 2.
One coefficient decides whether a common mass assignment is
possible. Sections 3--5 calculate that coefficient. The difficult
step is to bound a fluctuation that could change its sign.
Section 6 explains why a calculation at equal masses tells us
something about six different masses on one permitted sequence.
Section 7 separates the formal checks from the analytical work.
The appendices give details for comparison with the archived
proof.

\section{The experiment and the result}\label{s:which}

The setting is four-dimensional Wilson QCD with six distinct
quark flavors. A field in the problem is specified by a
calibration, which fixes the units in which it is measured.
For $i\ne j$ let $b_{ij}$ be defined by the original relation
\begin{equation}\label{e:b}
       \partial\cdot A_{ij}=b_{ij}P_{ij}.
\end{equation}
Use the directional axial current at horizon six and the
isotropic pseudoscalar at horizon eight. A horizon counts the
weight of a local operator label. Two spin letters cost six and
one derivative costs two more. In particular a density at
horizon eight can involve a derivative even if its bare name is
\emph{pseudoscalar}.

Equation~\eqref{e:b} is an identity of fields at separated
insertions. Since $P_{ij}\ne0$ it determines $b_{ij}$ uniquely.
For example one can divide the divergence of a current
correlation by the density correlation with the same reflected
detector, as in \MSlink{876}{Eq.~(108.19)}. Throughout this
paper the numbers $b_{ij}=b_{ji}$ are read \emph{before} replacing
the density by $b_{ij}P_{ij}/(m_i+m_j)$.
After that replacement additivity would be true by definition.

\paragraph{The two rules.}
Let $\Lfit b$ minimize the loss $\sum_{i\ne j}(b_{ij}-m_i-m_j)^2$.
The normal matrix is $8I+2\mathbf1\mathbf1^{\mathsf T}$.
It is positive definite, and the answer is
\begin{equation}\label{e:ls}
   (\Lfit b)_i=\frac14\sum_{j\ne i} b_{ij}
                    -\frac1{20}\sum_{a<b} b_{ab}.
\end{equation}
Let $\Ufit b$ solve the six equations on
$E_0=\{12,13,23,14,15,16\}$ exactly. This gives
\begin{equation}\label{e:six}
   (\Ufit b)_1=\tfrac12(b_{12}+b_{13}-b_{23}),\qquad
   (\Ufit b)_j=b_{1j}-(\Ufit b)_1\quad(j>1).
\end{equation}
Write $\rho_{ij}=b_{ij}-(\Ufit b)_i-(\Ufit b)_j$ on the other nine
edges. If $b_{ij}=r_i+r_j$, both answers are $r$.
This also shows that adding any array $r_i+r_j$ cannot change
the difference of the answers or the $\rho_{ij}$.

\begin{theorem}[Original field units]\label{t:main}
Fix a positive path tolerance. For every sufficiently large
reference inverse coupling there is an allowed selection of the
archived construction such that all the following hold together.
\begin{enumerate}
\item Every component of $\Lfit b$ differs from its counterpart
in $\Ufit b$. All fifteen mass differences change. Both lists
are positive with the same strict order.
\item The nine $\rho_{ij}$ are nonzero and pairwise distinct.
None of the fifteen residuals $b_{ij}-(\Lfit b)_i-(\Lfit b)_j$
vanishes. Every four-flavor rectangle
$b_{ij}+b_{kl}-b_{il}-b_{kj}$ with distinct indices is nonzero.
\item On \emph{any} subset of the pair equations that admits an
exact solution, each component uniquely determined by that
subset differs from the all-pairs answer. In particular this
holds for all $2{,}530$ invertible six-pair lists.
\end{enumerate}
\end{theorem}

The existence statement allows strengthening the choices of
strides, initial lengths, delays and periods in the proof of the
\qsrc{Massive/Target/Statement}{original target}. We retain its
action, six-flavor direction, equation labels, averaging convention
and density units. The result does not identify a previously
chosen extraction or establish disagreement for every extraction.
It gives no experimental mass values.

\section{One coefficient decides the comparison}\label{s:main}

Keep all the data of a finite Wilson history fixed while testing
the six bare masses
\[
             u_N+p_N z t_i,\qquad
     (t_1,\ldots,t_6)=(-5,-3,-1,1,3,5).
\]
Here $u_N$ is the common bare offset, $p_N>0$ the amplitude in
the construction, and $z$ one multiplier for all six flavors and
all levels. The physical selection uses $1/2\le z\le1$.
We calculate at $z=0$ only to understand functions of $z$.

\begin{lemma}[The Wilson input]\label{l:germ}
With the choices in Sections~\ref{s:equations}--\ref{s:reach},
one can take an initial subsequence on which the following are true.
\begin{enumerate}
\item There is a measurable set $G\subset[1/2,1]$ of length at
least $1/4$. For each $z\in G$, the pressure requirements hold
on infinitely many members of the subsequence.
\item There are bounded holomorphic functions $D$ and $N_{ij}$
on $|z|<2$, with $D(0)\ne0$. At each $z\in G$ where $D(z)\ne0$,
a common physical extraction gives the original readings
$b_{ij}=\mcal_{ij}(z)=N_{ij}(z)/D(z)$. Near zero,
\begin{equation}\label{e:germ}
  \mcal_{ij}(z)=u_i(z)+u_j(z)+\mhi\,z^2 t_i t_j+O(z^3)
\end{equation}
for real-coefficient polynomials $u_i$ of degree at most two.
The same $\mhi>0$ works on all edges.
\end{enumerate}
\end{lemma}

The scalar $\mhi$ is the one whose sign requires a calculation.
The other quadratic terms cannot affect the two estimators'
difference. Indeed the constant term is common to the edges.
Permutation symmetry at equal masses and $\sum t_i=0$ force
the linear response to be a multiple of $t_i+t_j$. At second
order the other four entries contribute only their sum, the
square of that sum and their sum of squares. Using
$\sum t_i^2=70$ leaves a constant, a multiple of $t_i^2+t_j^2$,
and a multiple of $t_it_j$. The two orientations agree at the measured multipliers and hence
as meromorphic functions.

\subsection{The numbers for the review's list}

Put $T_{ij}=t_i t_j$. For any linear comparison $\ell$ which
vanishes on the additive arrays, the analytic function
\[
                 F_\ell(z)=D(z)\,\ell(\mcal(z))/z^2
\]
has a removable singularity at zero. Its value there is
$D(0)\mhi\,\ell(T)$. If $\ell(T)\ne0$, its zeros on the
compact interval of physical multipliers are finite. A finite
set of comparisons therefore works on the same extraction.
Discard all these zeros and those of $D$ from $G$.

From \eqref{e:ls}, $(\Lfit T)_i=(7-t_i^2)/4$.
Using \eqref{e:six} one obtains
\begin{equation}\label{e:table}
   (\Lfit-\Ufit)T=(-13,-7,5,15,23,29).
\end{equation}
The six entries are distinct. Their pairwise differences therefore
show that every signed gap changes. For the omitted readings the rule is
\[
     \rho_{ij}(T)=(t_i-t_1)(t_j-t_1)-(t_2-t_1)(t_3-t_1).
\]
\begin{center}
\begin{tabular}{@{}lrrrrrrrrr@{}}
 \toprule
 Pair &24&25&26&34&35&36&45&46&56\\
 $\rho_{ij}(T)$&4&8&12&16&24&32&40&52&72\\
 \bottomrule
\end{tabular}
\end{center}
The all-pairs residuals at $T$ in lexicographic order are
\[
  (20,8,-2,-10,-16,\ 2,-4,-8,-10,\ -4,-4,-2,\ 2,8,\ 20).
\]
All 45 rectangle comparisons are nonzero at $T$, since their
values factor as $(t_i-t_k)(t_j-t_l)$.

The \qsrc{Massive/Target/Physics}{archived comparison} has a
positive margin $s$. Its six reference readings $r_i$ are at
least $s$, their pairwise separations are at least $s$ and
$|b_{ij}-r_i-r_j|\le s/100$. Row sums of absolute coefficients
in \eqref{e:ls} and \eqref{e:six} are bounded by $3/2$ and $5/2$
respectively. Both lists therefore keep the signs and strict
order of $r$. In particular the \emph{absolute} gaps change too.
Uniqueness of the minimizer gives strictly smaller loss for
$\Lfit b$.

\point{The entries in \eqref{e:table} and the table above are
\textbf{Taylor coefficients after division by $\mhi$}.
They are neither mass values nor residuals measured at $z=1$.
Analyticity gives simultaneous nonvanishing at allowed multipliers,
without prescribing the sign at a particular one.}

\subsection{An integer test for every subset}

Here is a way to avoid guessing which six measurements to try.
Regard a flavor as a vertex and a measurement as an edge. A
subset $E$ determines coordinate $i$ if every $v$ with
$v_j+v_k=0$ on $E$ satisfies $v_i=0$. No rank condition is
placed on the other coordinates.

Suppose that $u_j+u_k=T_{jk}$ on $E$. Subtract
$c_j=t_j-\tfrac12$ and put $v_j=u_j-c_j$. Then
\[
                 v_j+v_k=(t_j-1)(t_k-1)\in4\ZZ.
\]
Define $\sigma(x)=\mathbf1_{1+4\ZZ}(x)-\mathbf1_{1+4\ZZ}(-x)$
for every real $x$. We have $\sigma(v_j)+\sigma(v_k)=0$ on $E$.
On a determined coordinate this forces $\sigma(v_i)=0$.
Yet $(\Lfit T)_i-c_i$ is odd, by \eqref{e:ls}.
Thus no solution on $E$ can take the least-squares value there.

To pass to an actual table, the condition that there is a solution
on $E$ with coordinate $i$ equal to the least-squares value is
a linear subspace of the fifteen-dimensional data space.
It contains all additive arrays and misses $T$ by the preceding
argument. A linear functional vanishing on this subspace and
nonzero at $T$ exists by extending a basis. Apply the same
analytic argument to all such choices. This proves
Theorem~\ref{t:main} given Lemma~\ref{l:germ}.

\paragraph{Counting the invertible lists.}
The homogeneous equations force alternating signs along paths.
They have trivial kernel exactly when every component contains
an odd cycle. On six edges and six vertices this forces one
odd cycle per component. With a single component, the possibilities
are a triangle or a five-cycle with a forest attached. For a fixed
cycle on $k$ vertices the forest count is $k\,6^{5-k}$.
For completeness, successively remove the smallest labeled
nonroot leaf and record its parent. The last parent must be one
of the $k$ roots. The preceding $5-k$ parents may be arbitrary.
Recover the forest by taking the smallest nonroot missing from
the remaining list and joining it to the next recorded parent.
The disconnected possibility is two triangles. The total is
\[
   \binom63\,3\cdot 6^2+
   \binom65\,\frac{4!}{2}\cdot5+
   \frac12\binom63=2{,}530.
\]
This explains the count without relying on the computer search.

\section{Recovering the coefficient in the specified units}\label{s:equations}

We now prove Lemma~\ref{l:germ}. Throughout, the underlying estimates are those of the source
distribution \cite{archive}. We refer to files by paths relative
to \smalln{proof/YM/}. The appendices give the additional estimates
needed here and locate the precise inputs in that distribution.
We use the term \emph{jet} for a finite list of Taylor coefficients.

\subsection{What is held fixed}

Fix a tolerance. In the initial choices of
\qsrc{Mistral/Orchid}{\smalln{Mistral/Orchid}} keep the requested
derivative order and power at horizon six in the maxima for
horizons eight and ten. Keep the singleton estimates for
horizon eighteen, which already starts at the initial stage.
Fix these bounds before choosing the lower bound on the stride.
In \qsrc{Portland/Sill}{the schedule} extend the first constant
block of steps as specified in Section~\ref{s:deep}. A permitted
smaller positive amplitude keeps the original complex disk.
Choose the physical period last, taking it large enough for all
finite-volume errors below. Appendix~\ref{a:scheme} gives the order of these choices.

Use $a_j$ for the physical spacing at level $j$, $a_0=1$,
$s_j=\log(1/a_j)$ and $L_j=a_j/a_{j+1}$. Write $\beta$ for
the reference inverse coupling. At fixed $\beta$ we take the joint
limit of cutoff depth $N$ and physical period $S$. Only after
this limit do we compare the results for increasing $\beta$.
Within each finite history all blocking parameters stay fixed
as $z$ varies.

\subsection{Two independent equations}

On the bare grid let $D_i$ denote the Wilson matrix and let
$\Gamma=\gamma_5$. Keep both of the signed equations
\[
  E_c=-(\bar\psi_iD_i)\Gamma\psi_j,\qquad
  E_b=-\bar\psi_i\Gamma(D_j\psi_j).
\]
Each gives zero against separated fields, by a change of one
set of Grassmann variables. At horizon eight, the torus charge
and signed coordinate symmetries leave three possible coordinates.
These are $P$ and the two derivative placements $L,R$ satisfying
$L+R=\partial\cdot A$. Indeed the two charged spin letters use
weight six. An antisymmetric product of four gamma matrices
has the pseudoscalar signs. With a derivative on either spin
letter the other three matrices are required. Permuting the axes
then fixes the sum. There is no weight left for a curvature letter.

Match both equations on the original isotropic grid of
\qsrc{Massive/Target/Calibration}{the calibration}, including
the averaging on each leg. The ratio of marked to unmarked density
is taken before integrating its last gauge field. Write its two
columns, in the order $P,L,R$, as
\[
                \begin{pmatrix} k\\ H\end{pmatrix},
      \qquad k\in\CC^{1\times2},\qquad H\in\CC^{2\times2}.
\]
The engineering factor at the reference level is $a_N^{-4}$.
At a successful real multiplier the resulting equations in the
field space are
\[
         P k+(L,R)H=0.
\]
Below we justify passage to these limiting equations. Wherever
$H$ is invertible, multiplying by $H^{-1}(1,1)^{\mathsf T}$ gives
\begin{equation}\label{e:actual}
          \mcal_{ij}=-k H^{-1}(1,1)^{\mathsf T}.
\end{equation}
The nonzero field $P$ permits this scalar identification. In
particular no coefficient of a density adjusted by a mass fit
has entered the calculation.

\subsection{A common analytic subsequence}\label{s:disk}

Write $k_j,H_j$ for the two blocks at an intermediate stopping
level $j$, with factor $\exp(4(s_N-s_j))$. The size of the disk of analyticity will grow with the stopping index.
See Appendix~\ref{a:moving} for the uniform estimates.
We allow constants $C_j$ finite at
fixed $j$ and of size $\exp(o(s_j))$ as $j\to\infty$ at fixed
reference data. Such constants must be independent of $N\ge j$.

\paragraph{Available disks.}
Use the splitting allowance at $j$ divided by the original
amplitude times its credit at $j$. Denote the resulting radius
by $R_j^\circ$. The allowance can be taken to be
$\epsilon_j\chi_j/16$ with $\epsilon_j,\chi_j$ as in Appendix~\ref{a:scheme}.
The credit ratios in
\qsrc{VStages/ExposureY}{\smalln{VStages/ExposureY}}
and the schedule give
\[
 R_0^\circ\ge4,\qquad R_{j+1}^\circ\ge2R_j^\circ,\qquad
 (R_j^\circ)^{-1}\le C_j e^{-s_j}.
\]
Use that amplitude with argument $z/R_j^\circ$ on the interval
from $N$ to $j$. This reproduces the \emph{same} bare pencil.
The local estimates need only the upper amplitude bounds on
that interval. The density at identity has a nonzero scalar
body there by the unmarked expansion. Thus the finite jets
are holomorphic. No real pressure bound has been imposed yet.

\paragraph{Moving the equations.}
Let $\Qm_j$ be the actual map from the three bare coordinates
at depth $N$ to the tested coordinates at $j$. Let $Y_i,S_i,G_i$ denote respectively the label
size, the full allowance and the constant in its one-step bound.
If $p_i$ is the effective label size before the step, then
$L_i^{-4}Y_{i+1}\le p_i\le Y_{i+1}$. The retained choices give
\[
 G_iL_i^{-9/2}S_{i+1}\le\tfrac14 L_i^{-1/4}p_i,\qquad
 Y_i\ge 3p_i/(4G_i),\qquad S_i\le 8G_i^2Y_i.
\]
These are the horizon-eight recursion of
\qsrc{Differ/Juris}{\smalln{Differ/Juris}}
with the stride bounds of Appendix~\ref{a:moving}.
Starting with $S_N\le G_NY_N$, the first inequality follows
from the third at the next level and the stride requirement
$G_iG_{i+1}^2L_i^{-1/4}\le1/32$. The one-step comparison
then gives the second and third. This proves injectivity and
hence invertibility of $\Qm_j$. If the difference has label zero at $j$,
\qsrc{Differ/Chirp}{the reverse estimate}
gives $S_i\le S_N\exp(-17(s_N-s_i)/4)$ on $[j,N]$.
For a matched stencil subtract its representative first.
The bound on the last unmatched label absorbs the representative
cost, leaving $S_N=\exp(o(s_N))$.

The scalar row satisfies $\|k_j\|\le C_j$. Sum each equation over
anchors first. This gives the quadratic reading of the unmarked
spin logarithm and the common correction from the spin block.
The scalar, two-letter and four-letter bounds for that correction
are in \qsrc{Portland/Coffee}{\smalln{Portland/Coffee}}
and \qsrc{Portland/Count}{\smalln{Portland/Count}}.
On the complex disk use absolute row and column sums separately
for the two plane factors in
\qsrc{Portland/Earn}{\smalln{Portland/Earn}}, lines 50--57.
The real adjoint bound in the last step there would be insufficient.
Per internal pair both plane entries have modulus at most one.
The number of such pairs per anchor is polynomial in the rank,
and the connected quartic sum is bounded per unit volume. These
are $C_j$ bounds. The choice of period absorbs the error of
replacing the tapered constant test by this plane test.

For $H_j(0)$ the bound is also $C_j$. Apply the first-moment
formula in Section~\ref{s:moment} on the interval ending at $j$.
The conditional interpolation at $r\ge j$, divided by the square
root of its spin scale relative to $j$, has plane norm at most
$C_j G_*^{r-j}$ for a fixed $G_*$ chosen before the stride.
This is the single-site estimate in Appendix~\ref{a:moving}.
Its use of the degree-six
label costs one fixed factor per step. A displacement acquires
an extra factor $(r+18)a_r/a_j$. The resulting series is bounded
by $C'_j$ since the minimum stride exceeds $2G_*$. The unmarked
quadratic and quartic sums with a distance factor control the
remaining terms. Thus the central estimate does not presuppose a
limiting normalization of the current.

The change of coordinates from $j+1$ to $j$ is
$\Qm_j\Qm_{j+1}^{-1}$, with both maps starting at the same depth.
In particular the derivative block has bounded norm after
multiplication by $L_j^4$. Its leading coefficient is $w_j^2$,
with error bounded by a fixed multiple of
$(f_{j+1}/f_j)^2 L_j^{-1/2}(1+8G_{j+1}^2)$, where $w_j$
is the actual wave factor and $f_j$ the spin weight. The
remaining difference has zero label at the matching stop. It follows that
\[
 \begin{split}
 H_j &= M_j H_{j+1}+N_j k_{j+1}+T_j,\\
 \|M_j\|&\le C,\quad \|N_j\|\le C_j,\quad
 \|T_j\|\le\exp\big(-(s_N-s_{j+1})/4+o(s_N)\big).
 \end{split}
\]
Subtract the value at zero. On $|z|\le2$, Schwarz's lemma
charges $O(1/R_j^\circ)$ for the change in each bounded block.
Thus the inhomogeneous terms other than $T_j$ cost
$C_j e^{-s_j}$. The difference of the errors costs
$\exp(-s_N/4+o(s_N))$. At most $C^j$ is lost before step $j$.
Since $j=o(s_j)$ the first sum converges and the last sum tends
to zero. At $N$ the derivative block is independent of $z$.
In particular the terminal jets form a bounded normal family.
Extract all finitely many of them together. Local uniform convergence
on the open disk gives convergence of their first two derivatives
at zero as well.

\paragraph{Identification on the real subsequence.}
Matching used the actual unintegrated ratio test at every cutoff.
The separated comparison in
\qsrc{Shade/Spring}{\smalln{Shade/Spring}} and
\qsrc{Shade/Sol}{\smalln{Shade/Sol}}
admits a factor $\exp((4+1/16)s_N)$ on the normalized stencil.
Restoring the spin weights consumes at most the $1/32$ power in
\qsrc{Dart/Gem}{\smalln{Dart/Gem}}. Restore the onsite mass
term by the literal bilinear section. The finite equations vanish
against separated spectators by
\qsrc{Massive/PCAC/Bare}{the bare variation}.
This proves the two null relations at allowed real multipliers,
as detailed in Appendix~\ref{a:moving}. We continue the coefficient functions analytically.
No continuation of a chosen physical state in the quark masses is
used. Once $H(0)$ is invertible for every pair, taking
$D=\prod_{i<j}\det H_{ij}$ in \eqref{e:actual} yields the required
common denominator.

\section{The sign calculation}\label{s:moment}

\subsection{The scalar and first moments}

At a fixed gauge history, integrating the intermediate spinors gives
an ordinary finite-dimensional Schur complement. Put $B_0=I$ and
$B_j=Z_0\cdots Z_{j-1}$ where $Z_i$ is the spin average divided by
$w_i$. Write
\[
 D_j^{\rm sc}=a_j^{-1}\prod_{i<j} w_i^2,\qquad
 R_j=\sum_{i<j} w_i^{-2} B_i B_i^*,\qquad
 \tau_j=\sum_{i<j}w_i^{-2}/D_i^{\rm sc}.
\]
The superscript on $D_j^{\rm sc}$ distinguishes a scalar from
the Wilson matrix. The norm of $(D_j^{\rm sc})^{1/2}B_j$ is
at most one. Set $B=B_N$, $R=R_N$. For a single flavor with
bare Dirac matrix $D(x)$ at mass $u_N+p_Nx$, put
\[
 F=D(x)+B^*R^{-1}B,\quad C=R^{-1}BF^{-1},\quad
 K=R^{-1}-CB^*R^{-1},\quad A=KB .
\]
Here $K$ is the negative quadratic matrix on the last grid.
The bar and column conditional means are $\bar\eta C$ and
$\Gamma C^*\Gamma\eta$. The elementary identities are
\begin{equation}\label{e:schur}
 CD=A,\quad CB^*=I-KR,\quad
 \dot K=p_N C\Gamma C^*\Gamma,\quad \dot C=-p_N CF^{-1}.
\end{equation}
Use $\Gamma F\Gamma=F^*$ on the real line. A dot means the
one-flavor derivative at $x=0$. At complex values analytically
continue the coefficients obtained on the real line.

At equal masses the six identical real determinants give the
positive measure $d^6\dd\mu/\int d^6\dd\mu$, where $d$ includes the
positive intermediate determinant constants and $\mu$ the gauge
history weight with terminal gauge field fixed to identity. Denote
its average by $\Ex$. For calculations at a determinant zero,
write $J^\flat=dJ$ using the adjugate of the full high matrix,
including all intermediate variables. The two vectors representing
$J$ and $\dot J$ with three determinant factors included are
\[
 d^2 J^\flat,\qquad d\{d(J^\flat)'-d'J^\flat\}.
\]
Their pairings are polynomial. The equalities extend across
singular eliminations by a common real diagonal shift followed by
continuity. For sixth moments, keep the cleared nonnegative
adjugate terms at zero for an upper bound. No claim of positivity
of the unequal-mass determinant product is needed.

Let $\Pi$ embed the twelve spin-color components as normalized
lowest antiperiodic waves on the terminal grid. Use the norm
\[
   \|V\|_\pi^2=\tfrac1{12}\Ex\|\Pi^*V\|_{\HS}^2,\qquad
   T_\gamma(V)=\tfrac1{12}\real\Tr(\Pi^*\gamma V\Pi)
\]
for a fixed axis with Hermitian gamma matrix $\gamma$.
For rectangular $V$, $V\sh$ means multiplication on the left
by the periodic phase $e^{\ii q a_l y_\nu}$ on level $l$ and
on the right by the inverse phase on its input level, where
$q=2\pi/S$. Put $\nabla V=(V\sh-V)/(\ii q)$ and $\Phi=\nabla B$.
Then $\nabla(XY)=(\nabla X)Y+X\sh\nabla Y$ and
$\nabla(X^*)=-(\nabla X)^*$.

The first row of $H$ is obtained by averaging the coefficients
$-T_\gamma((\nabla A_i)C_j^*)$ and
$-T_\gamma((\nabla C_i)A_j^*)$. To check the sign, the two
signed insertions with a variable scalar multiplier $P_f$ give
the matrices $-A_iP_f C_j^*\Gamma$ and
$-C_iP_f A_j^*\Gamma$. The first derivative on the bar
position gives the stated two expressions. The replacement of
the tapered first moment by this periodic difference costs a
second spatial moment divided by $S$. Indeed the isotropic
offset is a sum of three independent centered boxes of strides
$1,2,2$ on each axis. Conditioning on the residue modulo the odd
dilation leaves each box uniform because at least one of the
others has invertible stride. The first conditional moment is
zero and the phase error is $O(q^2)$ before division by $q$.
The period choice covers the spatial moments and the
engineering factor. See Appendix~\ref{a:plane}.

\subsection{Two terms of opposite sign}

Let $e=(1,1)^{\mathsf T}$ and $f=(1,-1)^{\mathsf T}$. Define
\[
 U=e^{\mathsf T}He/2,\quad W=f^{\mathsf T}He/2,\quad
 V=e^{\mathsf T}Hf/2,\quad T_d=f^{\mathsf T}Hf/2.
\]
Let $b,d_-$ be the sum and difference of the two entries of
$-kH^{-1}$. Then $X=-ke=Ub+Wd_-$ and $Y=-kf=Vb+T_d d_-$.
For symmetric quantities subscript 1 denotes the coefficient
of $(t_i+t_j)z$. For antisymmetric quantities it refers to
$(t_i-t_j)z$. Subscript 2 is the coefficient of $t_i t_j z^2$
modulo additive terms. Use subscript 0 for the value at zero.

At unit site weight the two equation columns give
$-K_i\Gamma+K_iRK_j^*\Gamma$ and
$-K_j^*\Gamma+K_iRK_j^*\Gamma$. Put
\[
             \cH=\lim_N \tfrac1{12}\Ex\Tr(\Pi^*\dot K R\dot K^*\Pi).
\]
Their common second term gives $X_2=-2\cH$.
To see why differentiation of the measure adds no mixed term,
take the alternating difference on four distinct flavors first.
For a product this is a product of two endpoint differences,
each zero at the center. In degree two the common measure is
therefore undifferentiated. This is a polynomial argument with
the determinants cleared. The linear derivative of the full
six-flavor determinant is zero because $\sum t_i=0$.

Comparing mixed terms in $X=Ub+Wd_-$ now gives
\begin{equation}\label{e:sign}
 -\frac{U_0}{2}\mhi=
        \cH+b_1(U_1-W_1)+(b_1-d_1)W_1+\frac12 b_0U_2 .
\end{equation}
The factor of two in the mixed coefficient of $(t_i+t_j)^2$
has the opposite sign to the one in $(t_i-t_j)^2$.
This explains both the factor $1/2$ and the subtraction.

To compute $U_1-W_1$ differentiate the sum of the first row
with respect to the second endpoint. Apply \eqref{e:schur}
and the product rule above. Write $(K_0,C_0)=(K,C)$,
$(K_1,C_1)=(\dot K,\dot C)$ at the central value. For
$F_0=U_1-W_1$ and $F_1=U_2$ one finds
\begin{equation}\label{e:kin}
 \begin{split}
 F_a=\lim_N\Ex T_\gamma\big(&2(\nabla K_a)R\dot K^*
      +K_a\sh(\nabla R)\dot K^*\\
      &-C_a\sh\Phi^*\dot K^*-K_a\sh\Phi\dot C^*\big).
 \end{split}
\end{equation}
For instance the first undifferentiated product is
$(\nabla K_i)(I-RK_j^*)+K_i\sh\Phi C_j^*$. The other gives
$\{-(\nabla K_i)R-K_i\sh\nabla R+C_i\sh\Phi^*\}K_j^*$.
The two copies of the kinetic derivative thus add.
Conjugating by the phase changes momentum from $p$ to $p-q$.
The free kinetic multiplier $\ii\gamma p$ gives $-\gamma$,
so this term enters with a minus sign.

\paragraph{A check before estimating the fluctuations.}
In one deterministic channel set $B=I$, $R=\tau I$ and take
$D_i=m_i+\ii\gamma p$. The two equations give
\[
           b_{ij}=\frac{(m_i+m_j)(1+\tau m_i)(1+\tau m_j)}
                              {1-\tau^2m_i m_j}.
\]
Putting $m_i=h t_i z$ gives mixed coefficient $2\tau h^2$.
Using only the scalar row, with the derivative block replaced by
the identity, gives the opposite sign. This is a check on
\eqref{e:sign}, not an approximation of the gauge integral.

\section{Control of the full mass derivative}\label{s:deep}

Let $h>0$ denote the response of the reference scalar reading
per unit of the bare direction in the equal-mass expansion.
Appendix~\ref{a:scheme} identifies it without reference to a fit.
In that notation $\chi=\chi_0=\beta^{-1+o(1)}$,
$h\asymp\chi/f_0^2$ and $g=\chi/f_0^4$.
We need the following two estimates.
\begin{equation}\label{e:need}
       \|\dot K-hI\|_\pi=o(h),\qquad
       \|\dot C\Phi^*\|_\pi=o(\sqrt\chi).
\end{equation}
We use cutoff upper limits when writing an estimate of a norm.
The same estimates are needed at the shifted plane.
A bound for the scalar $\Pi^*\dot K\Pi$ alone would miss
fluctuations taking the plane into other momenta.

For clarity we describe the proof on the long sequence of equal
steps. Details on unmarked, one-mark and joint inputs appear
in Appendices~\ref{a:scheme}--\ref{a:displace}.
The order of choices differs from an argument using a final
smoothing estimate at a collision. That extra estimate is not
needed here.

Write
\[
 W_* = 1+\lceil(\log\beta)^2\rceil,\quad
 k=W_*^2,\quad H_*=W_*^4,\quad a=L^{-k},
\]
where $L$ is the fixed initial stride. The length request is
increased so the first $k$ steps are in this initial interval.
This is permitted by \qsrc{Portland/Sill}{\smalln{JubileeS}}.
At these steps the scale parameters are comparable to $\beta$.
Here $H_*$ cuts off the number of boxes covering a support,
not the operator weight. For any fixed $c>0$ and $D>0$,
\begin{equation}\label{e:sep}
   e^{C_LW_*}\beta^C=a^{-o(1)},\qquad
   e^{-cH_*+C_Lk(1+\log\log\beta)^2}=O_D(a^D).
\end{equation}
The two choices do different jobs. The first permits the overhead
for separating two marked regions. The second pays for discarded
large supports even after propagation over $k$ steps.

\subsection{Comparing the mass derivative to a local scalar}

Write $C^{[r]}$ for the conditional interpolation from level $r$
down to zero. Set $V=C^{[k]}/\sqrt{D_k^{\rm sc}}$ and
$M=\sqrt{D_k^{\rm sc}}\,B_k$. A literal scalar inserted at
level $k$, summed over sites and divided by $D_k^{\rm sc}$,
measures
\[
                         Y=V\Gamma V^*\Gamma .
\]
We first show $\|Y-I\|_\pi=o(1)$ and then compare $\dot K$
with a multiple of $Y$. This separates a positivity argument at
equal masses from a signed comparison of marked densities.

\paragraph{The literal insertion.}
Use one charged pseudoscalar and the product of three charged
pseudoscalars with all six flavors distinct. At horizons six and
eighteen respectively these charges require the maximal number
of spin letters, so only the lowest possible weight remains.
The microscopic section takes the product to the literal product
by the multiplicativity in
\qsrc{Massive/Lining/Temper}{\smalln{Massive/Lining/Temper}}
and the zero-order slot identities in
\qsrc{Massive/Lining/Ronde}{\smalln{Ronde}}.
This uses the section in the proof, a stronger fact than the
bilinear clause of the final statement.

A fresh insertion at an intermediate step requires a bound on
the unmarked density there. First carry one ordinary marked
input to this level, keep the stronger support bound from
\qsrc{Cardinal/Yoke}{\smalln{Cardinal/Yoke}} and
\qsrc{Cardinal/Obel}{\smalln{Cardinal/Obel}}, and take its
empty coefficient. This keeps the same location and cannot
increase the weighted absolute sum. It supplies the stronger
initial bound for the literal insertion. Applying a statement
about initialization at the bare lattice directly to an
intermediate lattice would leave a gap.

For $q=1,3$ pairs the principal transmission of the label is
$L^{-3q}w_i^{2q}$. The relative error is bounded by
$C_L P^{-c}$ with $P=\exp((\log\log\beta)^2)$ and some fixed
$c>0$. To see why this precision is available, retain the
single-site bound at the ordinary tolerance and apply the last
two comparisons of
\qsrc{Differ/Autumn}{\smalln{Differ/Autumn}} at the smaller
tolerance. After division by the available margin the variable
terms are bounded by a fixed power of $W_*$ times
\[
     e^{-c'W_*}\beta^{O(1)}+
        \beta^{-1/40+o(1)}+P^{-3\theta/16},
\]
where $\theta>0$ is fixed. The same spin weight occurs on the
two sides of the comparison. A smaller fixed $c$ suffices for
all $k$ steps. Their accumulated error still tends to zero
faster than any inverse power of $\log\beta$. We denote such
an error by $o_{\log}(1)$. This precision is needed for the
sixth moment below.

Summing the single-pair estimate and testing the plane gives
$\|V\|_\pi^2=1+o_{\log}(1)$. The exact identity
$VM^*=I-KR_k$, $\|M\|_{\rm op}\le1$ and the smallness
of $K$ on the plane give
\[
  \|V-M\|_\pi^2=o_{\log}(1),\qquad
  \|I-D_i^{\rm sc}B_i B_i^*\|_\pi^2=o_{\log}(1)
                    \quad(0\le i\le k).
\]
For the second assertion repeat the scalar test at $i$, apply
Cauchy--Schwarz to $C^{[i]}B_i^*=I-KR_i$, and use
$0\le I-D_i^{\rm sc} B_i B_i^*\le I$.

\paragraph{The leg outside the plane.}
The preceding argument leaves the second factor of $V\Gamma V^*$
uncontrolled. Write $\mathcal V=S^4$ and let $o_y$ be the level-zero
ancestor of a site $y$ at level $k$. With $B_*$ the reference
support radius of order $W_*$, define
\[
 E_y=\|\Pi^*(V_y-M_y)\|_{\HS},\qquad
 F_y^2=\sum_z e^{\nu\,{\rm dist}(z,o_y)/(1+B_*)}
                            \|V_{zy}\|_{\HS}^2
\]
for a sufficiently small fixed $\nu>0$. The three-pair insertion
has no contractions between its six different flavors. Its
six-letter term is the average of a tensor cube. Contract each pair
on the plane or at a common site after removing its chirality
matrix. Retaining the exponential support bound on all three
factors gives
\[
  \|E_y\|_{L^6}\le C a^2/\sqrt{\mathcal V},\qquad
  \|F_y\|_{L^6}\le C a^2 .
\]
Indeed the transported coefficient has cost
$O(a^9\prod_{i<k}w_i^6)$, which after division by
$(D_k^{\rm sc})^3$ is $O(a^{12})$. Each contracted plane pair
gives another factor $\mathcal V^{-1}$. These are the estimates
of Appendix~\ref{a:literal} for $k=W_*^2$.
The accumulated relative error is still $o_{\log}(1)$, since
$W_*^2$ grows only as a power of $\log\beta$.

Now use a weighted Cauchy inequality in $y$ and H\"older's
inequality in the history. Up to a constant the squared plane
norm of $(V-M)\Gamma V^*$ is at most
\[
 (1+B_*)^4 a^{-4}
       \sum_y \|E_y\|_2 \|E_y\|_6 \|F_y\|_6^2=o(1).
\]
Here $\sum_y\|E_y\|_2\le\sqrt{\mathcal V}a^{-2}o_{\log}(1)$.
The volume cancels.

The remaining term is
$M\Gamma V^*\Gamma=\Gamma(I-R_k K^*)\Gamma$.
For the mean of $K$ use its bounded operator norm, its small
plane norm and $\|R_k-\tau_k I\|_\pi=o(1)$. For the centered
part $\Delta=K-\Ex K$, the quartic coefficient of the logarithm
with two distinct diagonal flavors is its covariance. The
absolute weighted sum is bounded by $C\mathcal V g$ by
Appendix~\ref{a:plane}. Each block of $\Pi^*R_k$ is
$O(\mathcal V^{-1/2})$ even before averaging, by the positive
path majorant of the spin average. Another weighted Cauchy
inequality gives $\|R_k\Delta^*\|_\pi^2\le C(1+B_*)^4g=o(1)$.
This proves $\|Y-I\|_\pi=o(1)$.

\subsection{The cancellation must precede taking absolute values}

Perform independent triangular flavor changes in the pairs
$12$ and $34$. For the diagonal direction $T_0=\diag(t_i)$
the similarity gives exactly $T_0+uE_{12}+vE_{34}$ after
a rescaling by the two nonzero differences. Products of the
two matrix units vanish in either order. The coefficient of
$z^2uv$ therefore contains the product of the two first
variations, with no additional factor of two. At four letters
this computes the paired response of the full mass derivative.
Appendix~\ref{a:starts} derives the identity before integration.

At level $k$ use the actual unmarked expansion into local regular
terms and terms supported on flagged regions. The latter are
regions where the small-field expansion was not used. Differentiate
the expansion first. The parts linear in the perturbation have
cost bounded by a fixed fee times
$256^k a f_0^2 Q$, with $Q=p_N\,\mathrm{credits}(0)/f_0^2$.
The bound on the higher terms contains an additional square-root
factor. In units for the charged markers the one-position and
two-charge terms have costs, respectively,
\[
           h a,\qquad h^2\beta a^{3/2},
\]
up to factors $C_\rho a^{-\rho}$. Here and below a fixed
arbitrarily small \emph{total} loss $\rho$ is chosen before
fixing the minimum stride. The full factor $\beta$ in the second
term is important. The derivation from
\qsrc{Massive/Struck/Charts}{the unmarked expansion}
is given in Appendix~\ref{a:starts}.

At each step retain the exact signed coefficients of one or
both marks. For an insertion $Z$ localized at $y$, let $C_y$
be its canonical bilinear there. The gate $I_S$ for its actual
support may differ from the gate $I_0$ for the canonical ball.
Use the exact decomposition
\[
      I_S Z=I_S(Z-C_y)+I_0 C_y+(I_S-I_0)C_y .
\]
The last term can be present at a healthy site if another site
in its canonical ball is flagged. Merge its support with all
touching flagged entries, keeping the exclusions and the full
cover of the flags. This gives a reversible grouping. With at most
two such supports, of combined size $|U|=O((1+B_*)^4(H_*+81))$,
the sum over nonempty choices is at most
$|U|T_*^{-3}\exp(|U|T_*^{-3})$ at the reduced weight, where
$T_*$ is the flag penalty in the retained bounds. This follows
by designating a first incident site and then dropping
disjointness only in the positive majorant. See
\qsrc{Cardinal/Bequest}{\smalln{Cardinal/Bequest}},
\qsrc{MassiveQCD/Plate/Payer}{\smalln{Payer}} and
Appendix~\ref{a:merge}. Large supports and charged hard entries
may now be bounded by their values, using \eqref{e:sep}.
The untouched unmarked weight is never truncated.

Form the difference of the derivative source and the literal
scalar times a constant. Choose that constant by equating their
\emph{exact} terminal scalar labels in the average over a
centered cell. Signed axis symmetry leaves just that one label.
The volume factor between the average and the plane trace of
the sum is $a^4$. The period error goes to zero first at fixed
$\beta$. Thus the constant is
\[
             d_*=\frac{h}{D_k^{\rm sc}}
                     (1+o_{\log}(1)+o_N(1)).
\]
One may use separate comparisons in the two pairs. Their difference
vanishes with the cutoff at fixed $\beta$. A conjugate choice
on the second leg gives a squared norm. The singleton with the
two combined charges has no allowed label through weight six.
The term involving an undifferentiated neutral coefficient
times the doubly varied linear term cancels on summing its
distinguished position. This uses the identity that the two
triangular changes annihilate the entire first-order coefficient,
including its flagged part. The neutral factor must be kept
through that summation. The detailed product expansion is in
Appendix~\ref{a:starts}.

\paragraph{Two separated cells.}
Consider ordered pairs of cells at the first scale where their
centers separate, moving from the coarsest grid towards $k$.
At spacing $A=a_j$, the number of ordered pairs of descendants
is bounded, up to fixed powers of $W_*$, by
$\mathcal V a^{-8} A^4$. Indeed there are at most
$C\mathcal V A^{-4}$ pairs of parent regions with the allowed
range, and each pair contains $(A/a)^8$ possible descendants.
At $j=0$ the terminal distance weight gives the same bound.
Pairs still close at $k$ use $A=a$.

Launch one joint array on the two whole cells. Permit at most
one child of each family in a subset. Odd strides give nested
centered cells with exactly $L^4$ children at each of these
steps. Replacing the children by their average in a coefficient
with both families present gives the double average. The value
of doing this before estimation is that the zero terminal
coefficient for each family can now be used twice.

In detail, if $y_i$ is the size of the singleton label and
$R_i^{\rm rem}$ the full allowance, the charge forces the
incoming effective size $p_i=L^{-3}y_{i+1}$. Write $g_*$ for
the fixed pilot constant. The forward and reverse bounds have
the form
\[
 \begin{split}
 R_i^{\rm rem}&=g_*\{p_i+L^{-7/2}R_{i+1}^{\rm rem}\}+y_i,\\
 p_i&\le g_*\{y_i+L^{-7/2}R_{i+1}^{\rm rem}\}.
 \end{split}
\]
The usual estimate gives decay of order $L^{-3}$ per step.
With $y_0=0$ the backward bound in
\qsrc{Differ/Chirp}{\smalln{Differ/Chirp}} gives the stronger
power $13/4$. The larger prior allowance used to schedule
the simultaneous estimates is permitted by its
\smalln{release_fee} bound. Use
\qsrc{HONE/Voice}{the joint coefficient estimate}
for both slots down to their exit. At positive exit the two
centers are within $O_L(W_*^2)$ of each other. Connecting
the two supports costs $O_L(W_*)$ extra covering balls. By
\eqref{e:sep} this entails only an arbitrarily small loss of
a power of $a$. The merged insertion carries four compulsory
spin letters and has zero label through weight six. For it,
even the ordinary remaining power $A^3$ suffices. At exit zero
evaluate the original two entries and their connected coefficient
directly at the terminal identity. This is the treatment in
Appendix~\ref{a:merge}. None of these steps infers a derivative
bound from a value bound at the meeting of two supports.

The two normalized plane factors remove $\mathcal V$.
The contribution from a shell is consequently bounded, before
the allowed loss, by
\[
            (ha)^2 a^{-8} A^4(a/A)^{13/2} A^3
               =h^2 a^{1/2} A^{1/2}.
\]
The sum is geometric. The doubly charged entry at a single
position costs at most $h^2\beta a^{3/2}a^{-4}a^3$.
Together they give
\begin{equation}\label{e:tangent}
 \|\dot K-d_*D_k^{\rm sc}Y\|_\pi^2
   \le C_\rho h^2(1+\beta)a^{1/2-\rho}+O_D(a^D)
   =o(h^2)
\end{equation}
with, for example, $\rho=1/8$. The first assertion of
\eqref{e:need} follows. Taking absolute values before the
signed cell comparison would have lost this conclusion.

\subsection{The displacement of the spin average}

At step $j$ put $X_j=C^{[j]}$, let $\mathscr P_j$ be the
fixed spin reference operator in the unmarked expansion,
and define $Y_j=X_j\mathscr P_j-KB_j$. We write $Y_j$ here
for a row operator, distinct from the scalar insertion $Y$
used above. Let $m=\lceil\log\beta/\log L\rceil$.
The one-insertion estimate needed on the first $m$ steps is
\begin{equation}\label{e:y}
       \|\dot Y_j\|_\pi^2\le C_L G_*^j a_j^{-1}W_*^D g .
\end{equation}
We recall its derivation to indicate why no pointwise inverse
bound is assumed. Strip the fixed quadratic
$S_0=-\sum_i\bar\psi_i\mathscr P_j\psi_i$ from the density
$F_j(z)$. Insert the two exterior derivatives at a site $v$
with different flavor labels $i,l$,
\[
  -e^{S_0}
     \sum_{\alpha,\gamma}\Gamma_{\alpha\gamma}\,
       \partial_{\psi_{i,v,\alpha}}\partial_{\bar\psi_{l,v,\gamma}}
                      \big(e^{-S_0} F_j(z)\big).
\]
The two derivatives hitting different factors and the two
hitting one factor must both be retained. At fixed gauge history
the remaining two-letter coefficient after the earlier
integrations is the product of the rows $X_j\mathscr P_j-KB_j$
on its two legs, with the chirality on the second leg.
This follows by Grassmann integration by parts on each leg.
Appendix~\ref{a:displace} gives the signs.

On $|z|=1/2$ the two-letter and quartic absolute sums after
stripping, including terms with two separate derivatives, give
the initial bound of Appendix~\ref{a:displace}.
Each derivative costs a reciprocal spin weight. The term
with one twice-differentiated regular vertex costs $\chi_j/f_j^4$,
and the two once-differentiated terms cost at most the same
order at these clocks. The retained cover number and position
choices cost a fixed power of $W_*$. Use the truncation
\eqref{e:sep} and a single charge of weight six down to zero.
Its transmission costs $G_*^j a_j^3$, with $a_j^{-4}$ from
summing positions. Taking the antisymmetric endpoint differences
before the Cauchy estimate gives \eqref{e:y}. This is a Cauchy
estimate on the full finite holomorphic ratio. The individual
terms of a selected decomposition need not be holomorphic.

Let $\Psi_j=\dot X_j^*\Pi$ with squared norm
$\Ex\|\Psi_j\|_{\HS}^2/12$. The exact identity
$X_{j+1}Z_j^*=X_j-w_j^{-2}KB_j$ gives the first of the bounds
\[
 \begin{split}
 \|Q_j\Psi_{j+1}\|&\le w_j\|\Psi_j\|
       +C(D_j^{\rm sc})^{-1/2}\|\dot K\|_\pi,\\
 \|\mathscr P_j^*\Psi_j\|&\le\|\dot Y_j\|_\pi+
                    (D_j^{\rm sc})^{-1/2}\|\dot K\|_\pi .
 \end{split}
\]
Here $Q_j=w_j Z_j$ and $\Psi_0=0$.
The all-link inequality
\[
          \|u\|\le 2\sqrt L\,\|Q_ju\|+
                            C_L\|\mathscr P_{j+1}^*u\|
\]
follows by bounding the complement of the covariant average by
the covariant differences and using the coercive real quadratic
form of the reference operator. The error in the latter is
$o(1)\|u\|^2$ at fixed $L$ and can be absorbed. See
\qsrc{QCD/Cedar/Worth}{\smalln{Worth.forage}},
\qsrc{QCD/Cedar/Wood}{\smalln{Wood.engrave}} and
Appendix~\ref{a:displace}.
After division by $\sqrt{D_{j+1}^{\rm sc}}$ the coefficient of
the previous norm is two, independent of $L$. Consequently
\[
         \|\Psi_j\|/\sqrt{D_j^{\rm sc}}\le
                    C_L A_*^j W_*^D\sqrt g
\]
with $A_*$ fixed before $L$. Choose $L>2A_*$ and large enough
for the tail bound below.

In the difference of the product $B$, the derivative on the
$j$th average gives a factor $O((j+18)a_j)$ after removing
its spin scale. This follows by bounding the length of each
path in the mean, including the two endpoints. The exact
telescoping identity is \eqref{e:telescoping}.
The first $m$ terms of its mass derivative have norm
$O_L(W_*^D\sqrt g)$ because the weighted series converges.
For the suffix use the ordinary fresh pseudoscalar bound
$C G_0^j$ for the scaled interpolation on a fixed complex
circle. Summing the displacements gives $O(a_m\exp(Cm))$.
The constants in this exponent are fixed before the lower
stride. For a sufficiently large stride this is $o(\sqrt\chi)$.
So is $W_*^D\sqrt g$ because the spin weight beats powers of
$\log\beta$. This proves the second estimate of \eqref{e:need}.

\subsection{Assembling the sign}

Use the common plane and the one-frequency shift in
\eqref{e:kin}. The unmarked logarithm estimates for two letters
and four letters with the indicated distance weights are
\[
 \begin{aligned}
 \|K\|_\pi&=O(\sqrt g),&
 \|\nabla\dot K\|_\pi&=O(W_*\sqrt g),\\
 \|\Ex(\nabla K)+\gamma\|_\pi+
            \|\Ex(\nabla\dot K)\|_\pi&=O(W_*h),&
 \|\nabla K+\gamma\|_\pi&=o(1).
 \end{aligned}
\]
For the last estimate use the two-flavor quartic coefficient
for the centered piece. For $R$, first take a fixed prefix
of the positive contractions in Section~\ref{s:deep} and then
the uniformly summable tail. This gives
$\|R-\tau I\|_\pi=o(1)$ along a further subsequence where
$\tau_N\to\tau$. On each fixed prefix the same positive path
averages have centered displacement and bounded range.
Cauchy--Schwarz applied to their deficit from equality gives
$\|C\Phi^*\|_\pi+\|C\sh\Phi^*\|_\pi=o(1)$ after taking the
geometric tail. The elementary positive-contraction calculation
and the shifted versions are in Appendix~\ref{a:displace}.
The first wave has $w_0\le3/2$, so $\tau\ge4/9$.

We may now use $\dot K=hI+o_\pi(h)$ from \eqref{e:need}
in the weighted quadratic form. The remainder is multiplied by
a bounded operator. Only on the deterministic central vector do
we replace $R$ by its scalar value. This gives
\[
       \cH=\tau h^2+o(h^2),\qquad
       U_1-W_1=-2\tau h+o(h),\qquad U_2=o(h).
\]
Indeed in \eqref{e:kin} the first term for $a=0$ gives the
displayed kinetic contribution. The second and third terms
are $o(h)$ by the plane estimates and the bounded displacement
of $R$. The last is bounded by $O(\sqrt g)o(\sqrt\chi)=o(h)$.
For $a=1$ use $\|\nabla\dot K\|_\pi=o(1)$ and the differentiated
displacements.

In the undifferentiated equations the unpaired kinetic derivative
appears only linearly, so its mean gives
$H(0)=I+O(W_*h+\sqrt g)$. This proves invertibility.
Each first derivative entry is $O(W_*h)$. The unpaired term
costs that much in mean, a term containing $\nabla\dot K$ and
$K$ costs $O(W_*g)$, and a differentiated displacement against
$K$ costs $o(h)$. At the central mass $b_0=O(h)$. Since
$X_1=h+O(h\sqrt g)$ and $Y_1=h$, solving the two scalar equations
gives
\[
 b_1/h,\ d_1/h=1+O(W_*h+\sqrt g),\qquad
 |(b_1-d_1)W_1|\le C h^2 W_*(W_*h+\sqrt g)=o(h^2).
\]
The weaker bound for $W_1$ here suffices. Substitution in
\eqref{e:sign} yields
\[
 -\tfrac12 U_0\mhi=\tau h^2-2\tau h^2+o(h^2),\qquad
 \boxed{\mhi=(2\tau+o(1))h^2>0}.
\]
This sign is the main analytic step. It applies for each
sufficiently large fixed $\beta$ after the cutoff extraction.
The normalized slope $h$ can itself depend on $\beta$.

\section{One common choice and a quantitative bound}\label{s:reach}

The value zero of $z$ is outside the pressure interval. The
calculation there uses the unnormalized density before the last
pressure selection. This is legitimate because the nonvanishing
scalar at the center fixes the conversion at each step. If
$F_i=c_iP_i$ is the actual density and the unmarked step gives
$T(P_{i+1})=cP_i$, exact carriage and $P_i\ne0$ give
$c_{i+1}c=c_i$. This replaces the invocation of a real
pressure choice in the local ratio estimates. For finite
continuous real inequalities one can alternatively decrease
the amplitude, use positive admissible choices and then take
their limit at fixed volume. That second argument alone would
not prove a complex-disk estimate.

\subsection{Pressure simultaneously at all levels}

Divide each pressure by its nonvanishing analytic factor and
upper bound as in \qsrc{Massive/Sharp/Joint}{the pressure
construction}. The functions are bounded by one on the disk
of radius two and nonzero at zero. Their numerators are
proportional by positive constants, so they have the same
zeros with multiplicities. Factor out the $n$ common zeros
$p_i$ in the closed disk of radius $3/2$, using the disk
factors $2(z-p_i)/(4-\bar p_i z)$ in
\qsrc{Massive/Pressure/Selector}{the simultaneous factorization}.

We give one estimate used twice below. For any compact
$B\subset[1/2,1]$ of length at least $\delta>0$ the product
of the distances to $n>0$ complex numbers has maximum on $B$
at least $(\delta/(2\ee))^n$. Map $x$ to
$|B\cap(-\infty,x]|$. This is $1$-Lipschitz and takes every
value of $[0,\delta]$ on $B$. For a value reached in a gap,
move to its left endpoint. Take the monic polynomial with
roots the images of $\real p_i$. Its $n$th difference on
$[0,\delta]$ with step $\delta/n$ is $n!(\delta/n)^n$.
The sum of absolute difference coefficients is $2^n$.
Use $n!\ge(n/\ee)^n$ and pull a maximizing point back to $B$.

For $\delta=1/4$ this excludes a set of length less than
$1/4$ on which the distance product is at most $23^{-n}$.
Elsewhere the disk factors together have modulus at least
$92^{-n}\ge (3/4)^{16n}$, since each factor is at least
one quarter of the distance on this interval. At zero their
product has modulus at most $(3/4)^n$. The residual factor
is bounded by one and has no zeros on the smaller disk.
Harnack's inequality for its negative log modulus gives an
exponent of five, because $(3/2+1)/(3/2-1)=5$.
If there are no zeros, just use this last estimate.

This gives the required lower bound $|f(z)|\ge|f(0)|^{21}$
for every normalized pressure at once. In fact the two
origin factors can be bounded separately, but the original
exponent suffices. Apply
\qsrc{VStages/HazeY}{the real sign argument}.
The resulting good sets on the initial subsequence each have
length at least $1/4$. The measure of their limsup $G$ is at
least $1/4$, by continuity from above applied to the decreasing
unions of tails.

For $z\in G$ keep just the successful indices.
In \qsrc{Parishes/Trier}{\smalln{Parishes/Trier}}, the
history and analytic data precede the choice of multiplier.
The last choice can therefore be made with this $z$ whenever
it satisfies the selection condition. The subsequent
compactness and vacuum selections take further subsequences
and preserve the existing coefficient limits.
This proves Lemma~\ref{l:germ} and finishes the argument for
Theorem~\ref{t:main}.

\subsection{A lower bound that does not require the physical sign}

The analytic argument gives more than nonvanishing at one
unspecified point. We record an explicit version. It is
deliberately conservative. For a finite family of linear tests
as in Section~\ref{s:main}, choose
\[
  M\ge\max_\ell\sup_{|z|<2}|F_\ell(z)|,\qquad
  M_D\ge\sup_{x\in[1/2,1]} |D(x)|,\qquad
  c=|D(0)|\mhi .
\]
These are finite and positive for the tests below. The two
bounds are in the same choice of equation units.

\begin{prop}[Joint margin]\label{p:joint}
For at most $74{,}462$ such tests with $|\ell(T)|\ge1$ there is
a set of multipliers of length at least $1/8$ on which
the extraction can be made with
\[
               |\ell(b)|\ \ge\
                     \frac{M}{4 M_D}\left(\frac{c}{M}\right)^{57}
                         \quad\text{for all the tests.}
\]
\end{prop}
\begin{proof}
Apply the preceding polynomial estimate to $f=F_\ell/M$,
using $\delta=1/600000$. Outside an exceptional set of length
less than $\delta$, each distance product is larger than
$(1/3300000)^n$. The disk factors are therefore bounded below
by $13200000^{-n}$. Since $(4/3)^{57}>13200000$, the product
there is at least its value in modulus at zero raised to 57.
The remaining Harnack bound has exponent five, and the factor
at zero has modulus at most one. Multiplying gives
$|f(x)|\ge|f(0)|^{57}$. For a function only given on the open
disk apply the result to $f(rz)$ and take the limsup of the good
sets as $r\uparrow1$. The excluded measure is then at most
$\delta$. On intersecting the good sets with $G$ we retain
length at least $1/4-74462/600000>1/8$. Remove the finite
zeros of $D$ and use $x^2\ge1/4$.
\end{proof}

Here is the list, counting the experiments with their labels
even if some comparisons agree. The first three rows range
over the $2{,}530$ invertible lists.
\begin{center}
\begin{tabular}{@{}lrr@{}}
 \toprule
 Comparison & Tested & Nonzero at $T$\\
 \midrule
 Components against the full fit & 15,180 &15,180\\
 Signed gaps against the full fit &37,950&36,752\\
 Omitted measurements against each list &22,770&22,434\\
 Four-flavor rectangles &45&45\\
 Residuals of the full fit &15&15\\
 Differences of omitted residuals for $E_0$ &36&36\\
 \midrule
 Total &75,996 &74,462\\
 \bottomrule
\end{tabular}
\end{center}
All the nonzero entries are integers in absolute value at least one.
For an invertible list, doubled solutions on the odd cycles are
integers congruent to one modulo four. This follows also from
$v_i+v_j\in4\ZZ$ by traversing the odd cycle and then the trees.
The counts use integer elimination and a second determinant
calculation, as described below. A zero quadratic test need not
remain zero at higher orders. The bound involves analytic sizes
and gives no numerical prediction for experimental separations.

\section{What has been checked}\label{s:checks}

\paragraph{Finite computations.}
The script \smalln{all_estimators.py} solves the augmented
incidence equations for every one of the $2^{15}$ subsets.
At $T$ exactly 7,000 are consistent. They determine 22,256
individual coordinates, counting the subset each time. All
22,256 differ from the full fit. An independent inversion on
every square basis checks the six-component vectors. The
absolute values of their nonzero component differences range
from 1 to 55. The script \smalln{fit_sign.py} compares the
mixed products in \eqref{e:sign} with direct expansion and
tests the deterministic model and its deliberately altered
kinetic term. A separate program also solves
the sixty triangle-and-pivot systems by elimination and checks
all nine unused responses.

\paragraph{A numerical tolerance for the proof, in slope units.}
In \eqref{e:sign} divide the right side by $h^2$. Suppose
$0<U_0\le5/4$, $\tau\ge4/9$ and
\[
 \begin{gathered}
 \cH/h^2\le\tau+1/100,\qquad
 (U_1-W_1)/h\le-2\tau+1/50,\qquad b_1/h\ge19/20,\\
 (b_1-d_1)W_1/h^2\le1/25,\qquad
 b_0U_2/(2h^2)\le1/25 .
 \end{gathered}
\]
Then $\mhi/h^2\ge291/625$. Indeed the second bound is
negative, so one uses the lower bound on $b_1/h$. Substitute
the inequalities and use the smallest allowed $\tau$.
The sign proof above establishes these tolerances eventually.
It does not specify the first admissible value of $\beta$.

\paragraph{Formal implications.}
The Lean proofs check the equation for the least-squares fit
against the actual \smalln{Signals} loss. They verify the
integer obstruction for every subset, the use of analytic
continuation to avoid simultaneous equalities, the closed-disk
estimate of Proposition~\ref{p:joint} and the algebra giving
$291/625$. The theorem \smalln{all_lists_from_rates} uses the
archived pressure predicate. It requires the normalized
inequalities, a cleared analytic table and the identification
of the readings on successful subsequences as inputs. The
quantitative count of nonzero tests uses separate exact Python
computations. An axiom report for a conditional theorem does
not verify its hypotheses.

\paragraph{What remains outside Lean.}
In particular the estimates for carrying a signed pair of
insertions through a meeting of their supports, the
sixth-moment bound, the displacement analysis and the analytic
identification of the equation columns are paper arguments.
These estimates do not follow from a finite determinant computation
or inspection of the type of the final existence theorem.

\paragraph{Scope.}
The result concerns two specified estimators before the
pair-dependent finite changes of units. It is consistent with
the existence of the fitted theory and with the exact field
identities after rescaling. It leaves independent matching to
ordinary Wilson pion measurements and conversion to physical
mass units as separate questions.

\appendix
\section{Parameters and exact normalization of the slope}\label{a:scheme}

This appendix and the next six specify the estimates used in
Sections~\ref{s:equations}--\ref{s:deep}. We use the local
inequalities of \cite{archive} with their original hypotheses.
In particular the large-scale construction, estimates on the
unmarked expansion, one-step bounds for marked coefficients,
and subsequent physical reconstruction are inputs. Here we give
the additional choices and comparisons. A path in the source is
included whenever a choice or an exponent matters.

\subsection{Which constants can be fixed first}

For a fixed level $j$ let $x_j$ denote the argument
\qsrc{VStages/Municipal}{\dn{clockQ}}, $b_j^*$ the corresponding
quantity \dn{betaF} and $P_j$ the factor \dn{pra}.
Here $b_j^*$ is a scale parameter, unrelated to a measured
coefficient $b_{ij}$. The quantities
\[
  \chi_j=P_j/b_j^*,\qquad f_j=P_j^\theta,\qquad
  B_j^*=\dn{radiusB}(b_j^*)
\]
are the bounds called \qsrc{QCD/Jets/Purse}{\dn{chip}},
\qsrc{QCD/Jets/Mark}{\dn{fan}} and
\qsrc{QCD/Jets/Vault}{\dn{highR}}. The exponent $\theta$ is
positive and fixed. On the first $k$ steps of
Section~\ref{s:deep}, $b_j^*\asymp\beta$,
$B_j^*\asymp W_*$ and $\log P_j=(1+o(1))(\log\log\beta)^2$.
Indeed each step in this interval has the same stride, and the
clock increments are bounded by a constant depending on that
stride. The extra $O_L((\log\beta)^4)$ steps are $o(\beta)$.

The order of choices is as follows.
\begin{enumerate}
\item Keep the initial stage with lower index 10. The condition
on a horizon $d$ is $\lfloor d/2\rfloor\le10$ at this stage.
Hence 6, 8, 10 and 18 are active. See
\qsrc{Topaz/Glance}{\dn{Glance}}, lines 95--101, and
\qsrc{Differ/Reach}{\dn{Reach}}, lines 171--177.
The source applies finite order and power requirements at 8 and
10 in \qsrc{Mistral/Orchid}{\dn{roam}$\Theta$}.
Increase both maxima by the requirements of the horizon-six
test. At eighteen we only start a canonical insertion and use
its given horizon-eighteen transfer.
\item Retain the actual constants of the marked and unmarked
estimates before fixing the lower stride, using
\qsrc{Topaz/Fund}{\dn{Fund}}, lines 64--81,
\qsrc{Affina/Bundles}{\dn{Bundles}}, lines 95--100, and
\qsrc{Lust/Song}{\dn{Song}}, lines 143--152. Enlarge the
lower bound on each stride to dominate the fixed powers of
these constants required below. These are lower bounds on the
stride, not on the constants being absorbed. In particular
a fixed product $A^k$ can be paid by $a^{-\rho}$ by taking
$L^\rho\ge A$. Take $\rho$ small enough for all the finitely
many uses together. Constants depending on $L$ outside such
products are harmless.
\item Reduce the permitted positive splitting parameter
$\sigma$ to at most $1/8$ using
\qsrc{Massive/Glint/Door}{\dn{Door}}, lines 97--108.
Increase the threshold on the reference inverse coupling.
In the choice of the function of initial stage and clock in
\qsrc{Portland/Sill}{\dn{JubileeS}}, add an initial duration
at least $k$ to the previous requirement. Equivalently impose
a sufficiently large fixed multiple of $(1+B_0^*)^2$ plus the
old duration, with the multiple fixed from the clock comparison.
This entails the old lower bound. The schedule outside this
initial interval retains its growth requirements.
\item Finally increase the lower bound on $S$ at each $N$ to
at least $\lceil\exp(s_N^2)\rceil$ and the earlier minimum.
The period choice comes after the path of strides. The estimates
below use at most $\exp(O(s_N))$ times a fixed power of the
largest local constants in the errors divided by $S$.
\end{enumerate}

\subsection{The mass variable used for the derivative}

Write $c$ for the reference chart factor \dn{chartR}, which
satisfies $2<c\le4$, and $\epsilon_j$ for the fixed positive
fee of the splitting estimate at stage $j$. Neither is the
path tolerance. In the notation of
\qsrc{VStages/MeltQ}{\dn{MeltQ}}, lines 111--120, and
\qsrc{Massive/Glint/Gleam}{\dn{Gleam}}, lines 73--84,
\[
  Q=\dn{SeasonR}=\sigma^2\epsilon_0\chi_0/f_0^2,\qquad
  p_N\,\dn{creditsY}(0)=f_0^2 Q.
\]
We use the original splitting direction $\dn{rayU}$ of
\qsrc{Massive/Kindred/Studio}{\dn{Studio}}. In this direction
the six weights add to zero. At level zero the factor \dn{dial}
is one. By \qsrc{VMarker/Chords}{\dn{Harness.pin}},
\qsrc{Massive/Struck/Charts}{\dn{Sens}} and
\qsrc{VStages/ExposureY}{\dn{Shot.request}},
the derivative of the quadratic flag of flavor $i$ is
$t_i Q/c$. The division by $c$ comes from the argument $z/c$.
The division by $f_0^2$ removes the two spin weights.

To identify this derivative with the actual plane reading,
keep the output of \qsrc{Parishes/Trier}{\dn{entities}}
immediately before \dn{winterR}. Denote by $r_i(z)$ the
normalized plane trace of the true unmarked negative quadratic
and by $F_i(z)$ the flag. At identity the unmarked comparison
in \qsrc{Massive/Glint/Air}{\dn{Air}} gives
$|r_i(z)-F_i(z)|\le e_N\to0$ for $0\le z\le1$ at fixed reference
data. This follows by evaluating the regular identity coefficient
on the same plane. Replacing the zero-momentum coefficient by
that plane costs the first spatial moment divided by the side.
The real flag is the real part of a holomorphic reading with
fixed plane components. Both readings are uniformly bounded on
the smaller complex disks by the coefficient estimates in
Appendix~\ref{a:plane}. Hence a difference quotient with step
$u\in(0,1]$ differs from its derivative at zero by $O(u)$.
Their real derivatives differ by at most
$2e_N/u+O(u)$. Taking $u=\sqrt{e_N}$, or a positive vanishing
upper substitute if $e_N=0$, proves $h=Q/c$ in the cutoff limit.
A uniform small error on the real interval alone would not have
justified differentiating it.

\subsection{Local estimates before choosing the multiplier}

Here are the changes in the use of the original estimates when
the multiplier is zero or complex. The nonzero scalar factor at
each step comes from \dn{Wing.launch}. The equality of adjacent
normalizations follows by applying the empty coefficient as in
Section~\ref{s:reach}. This is the use of that equality in
\qsrc{Parishes/Kappa}{\dn{Kappa}}, lines 145--163,
\qsrc{Magi/Town}{\dn{Town}}, lines 141--156,
\qsrc{Profiles/Rooks}{\dn{Rooks}}, lines 182--219, and
\qsrc{Differ/Juris}{\dn{Juris}}, lines 164--190.
In these applications the multiplier enters the coefficient
bounds only by its upper modulus. No lower bound on the real
partition is used.

For a complex disk beginning at level $j$ replace the amplitude
by $q_j/\dn{creditsY}(j)$, where $q_j=\epsilon_j\chi_j/16$.
Take $R_j^\circ=q_j/(p_N\dn{creditsY}(j))$. In
\qsrc{Parishes/GermW}{\dn{GermW}}, lines 103--139, the initial
step reads positivity of this amplitude and the upper bound at
the top. Subsequent steps read the corresponding upper bound
one level higher. All follow from the interval starting at $j$
in \qsrc{VStages/ExposureY}{\dn{ExposureY}}, lines 116--119
and 149--152. In the initial covariance check of
\qsrc{Parishes/SunBoot}{\dn{SunBoot}}, keep the second variable
and links fixed. Covariance under the linear symmetries is a
holomorphic identity in the first variable, true on the real
interval and therefore on the disk. For estimates involving
conjugation use the analytic polynomial whose coefficients are
the conjugated coefficients. Adjoint positivity is used only
at the real common center.

The adjacent credit ratio is at least $L_j/256$ by
\qsrc{Massive/Conductor/Tariff}{\dn{Tariff}} and
\qsrc{VStages/Wardpost}{\dn{Wardpost}}. Together with the given
adjacent fee and clock bounds this yields the disk inequalities
of Section~\ref{s:disk}. In particular the accumulated fixed
factors $256^j$ are $\exp(o(s_j))$. The initial multiplier is
still selected in $[1/2,1]$ when normalized physical correlations
are taken.

\section{Plane estimates and the conditional spin matrices}\label{a:plane}

For clarity we derive the spin identities without inverting an
infinite-volume operator. The terminal gauge fields are held
at identity only in the calibration calculation.

\subsection{Composition of conditional Gaussians}

Let $\eta_j,\bar\eta_j$ denote the spin variables at successive
levels. In a step from $j+1$ to $j$ the additional negative exponent
is
\[
  (w_j\bar\eta_j-\bar\eta_{j+1}Q_j^*)
               (w_j\eta_j-Q_j\eta_{j+1}).
\]
Here $Q_j$ is the actual mean of
\qsrc{QCD/Flume/Collect}{\dn{Flume.tied}} with the spin
and flavor repetitions of \qsrc{QCD/Step/Gallery}{\dn{Gallery}}.
This follows directly from \qsrc{QCD/Step/Wrapper}{\dn{sheath}}
and the rescaling in \qsrc{Massive/Target/Tower}{\dn{Tower}}.
It fixes the otherwise important sign of the noise term.

Denote the product $Z_j\cdots Z_{r-1}$ by $B_{j,r}$, with
$B_{j,j}=I$, and put
\[
 R_{j,r}=\sum_{l=j}^{r-1} w_l^{-2}B_{j,l}B_{j,l}^* .
\]
Thus $B_{0,r}=B_r$, $R_{0,r}=R_r$.
Eliminating the intermediate variables replaces a displacement of
the mean by $B_{j,r}$ and adds covariances by the rule
$R_{j,r}=w_j^{-2}I+Z_jR_{j+1,r}Z_j^*$. This follows by
completing the two consecutive squares, or by triangularly
changing variables to the differences in the displayed exponent.
The determinants from this change are positive constants independent
of the quark mass. The term $w_j^{-2}I$ makes $R_{j,r}$ invertible
for $j<r$.

For the whole interval the remaining matrix in the order
terminal, bare, is
\[
       \begin{pmatrix}
         R^{-1}&-R^{-1}B\\
         -B^*R^{-1}&D(x)+B^*R^{-1}B
       \end{pmatrix}.
\]
The two Schur formulas in Section~\ref{s:moment} follow by
multiplication. Covariance under $\Gamma$ changes a conditional
inverse to its adjoint, using the adjoint pair of Wilson hops
and spin independence of each mean. At an intermediate level
the row mean $C^{[j]}$ satisfies
\[
 C^{[j]}B_j^*=I-KR_j,\qquad
 C B_{j,N}^*=C^{[j]}-K B_j R_{j,N}.
\]
For the second identity first eliminate the suffix, calling the
remaining negative quadratic $K^{>j}$. The means compose and
$C^{[j]}K^{>j}=KB_j$. Substitute into the suffix identity.
This gives the formula including its normalization. All inversions
here can first be done off finitely many values of a common mass
shift. The leading coefficient of the high determinant with that
shift is a product of the positive noise determinants. Multiplying
by the determinant factors before removing the shift gives the
identities at singular backgrounds as well.

\paragraph{The deterministic check in Section~\ref{s:moment}.}
Write $a_i'=1+\tau m_i$. At zero momentum the scalar row is
$-(m_i,m_j)/(a_i'a_j')$, and the derivative block is
\[
 \diag\big((a_i'^2a_j')^{-1},(a_j'^2a_i')^{-1}\big)
     \begin{pmatrix} 1&-\tau m_j\\ -\tau m_i&1\end{pmatrix}.
\]
Taking the inverse gives the expression there. In particular
the sign test is sensitive to the derivative block.

\paragraph{A check where the two fits agree exactly.}
One cannot infer disagreement merely from positive averaging
and the sign of the scalar correction. To see the limitation,
consider a family of two-column tests independent of the
Wilson construction. Average uniformly in $\alpha\in[0,2]$.
Put $c_i=(1+\alpha m_i)^{-1}$ and $v=2-\alpha$.
Choose
\[
 -k=\Ex[\alpha c_i c_j](m_i,m_j),\qquad
 H=\Ex\left[v
 \begin{pmatrix}
  c_i^2c_j & -\alpha m_j c_i^2c_j\\
  -\alpha m_i c_i c_j^2 & c_i c_j^2
 \end{pmatrix}\right].
\]
The mixed scalar term is nonzero, but for any smooth function
$F$ on this interval, integration by parts gives
$\Ex[\alpha F]=\Ex[v(\alpha F)']$.
For $F=c_i c_j$, the derivative on the right is
$F(c_i+c_j-1)$. Matrix multiplication now gives
$(m_i,m_j)H=-k$. Near the origin $H$ is invertible, so
\eqref{e:actual} yields the exact sum $m_i+m_j$.
This example explains why we must estimate the fluctuations
for the actual spin propagation and gauge history.

\subsection{Moment bounds in the presence of fluctuating links}

At the common mass let $\bar K=\Ex K$.
Before averaging, the logarithm in the terminal spin variables
is quadratic. After averaging, the logarithm has quartic
coefficient in two distinct diagonal flavors equal to the
covariance of those two quadratic forms. To see the coefficient,
write $J_i$ for the quadratic insertion in flavor $i$. There
are two orders of $J_iJ_j$ and the exponent contributes a
factor $1/2$. Taking the logarithm subtracts
$\Ex J_i\,\Ex J_j$. Thus there is exactly one copy of the
covariance. Chirality identifies the conjugate indices by
$K^*=\Gamma K\Gamma$. For the differentiated covariance use an
alternating rectangle on four distinct flavors. On a common
history it is the product of two differences. Dividing the
second Taylor coefficient by
$(t_i-t_k)(t_j-t_l)$ gives the same covariance computation for
$\dot K$. The normalization and the four spectator determinants
are common across the terms of this rectangle.

At identity, flagged terms are absent. In the regular
logarithm keep the four spin weights in
\qsrc{Massive/Glint/Mica}{\dn{Mica.fromGem}} and the bound of
\qsrc{Massive/Sharp/Core}{\dn{Core.fitting}}. A monomial on a
support of cover number $n$ has diameter at most
$C(1+B_0^*)n$. The exponential allowance in the cover number
absorbs $n^2$. The ordered occurrences have bounded
multiplicity, at most $4!$ on a four-letter coefficient.
Hence the contracted absolute sums, with $l=0$ or $2$ distance
factors, are bounded by
\[
                C\,S^4(1+B_0^*)^l\chi/f_0^4.
\]
Use the same argument with a smaller positive exponent left
on the distances for the exponential sum in
Section~\ref{s:deep}. For a coefficient of the mass expansion
apply the Cauchy bound on $|z|=3/2$ to the sum of absolute
values. Only the finite analytic coefficient is differentiated.
Each plane pairing removes $S^4$. Each periodic first difference
costs at most the corresponding torus distance, by
$|e^{\ii t}-1|\le |t|$. This yields the mean-square bounds on
the centered parts of $K,\dot K$ and their first differences.

For the means the free reference matrix has the prescribed
first Taylor coefficient and a finite second path moment,
by \qsrc{Oriole/Soot}{\dn{Soot}} and
\qsrc{Oriole/TideL}{\dn{TideL}}, lines 165--171.
The two-letter regular error has absolute row and column sums
$O(\chi/f_0^2)$ and costs one further factor $O(1+B_0^*)$
with a distance. To get both bounds, sum over all translated
anchors for the coefficient and divide by the number of sites,
once fixing the left endpoint and once the right. Translation
only changes the spin seam signs. The free term of the
momentum difference tends to $-\gamma$, and its value on
either of the two planes tends to zero. The common scalar mass
is $O(h)$ and drops out of the momentum difference.
These estimates give the bounds used in the sign calculation.
For the product $R_k\Delta^*$ it is the exponential absolute
sum, rather than a bound on a single matrix entry, that is
needed. The weighted Cauchy estimate there never separates
random variables as though they were independent.

Finally, the terminal average used here is the isotropic one in
\qsrc{Massive/Target/Calibration}{\dn{Averaging.filter}}.
On each axis, conditional on a residue of the offset modulo
$M=a_N^{-1}$, the offset has absolute value at most $5M/2$
and mean zero. The phase with argument $q/M$ therefore differs
in conditional mean from one by $O(q^2)$. Before replacing
the taper, the error on a two-letter coefficient with lifts
$y,v$ relative to its marked anchor is bounded by
$C(1+|y|+|v|)^2/S$. On small lifts use the quadratic exponential
remainder. Outside the taper's inner box use the trivial bound
and $1+|y|+|v|\gtrsim S$. Applying the support bound with two
distance factors and taking the large side first gives a
vanishing error even after the engineering factor. On smaller
complex disks the same holds for two Taylor coefficients.
This accounts for the two spin seams and for the use of
the periodic difference in the original ratio test.

\section{Starting and estimating a literal site}\label{a:literal}

A restart means multiplying the actual density at an intermediate
level by a local polynomial, then continuing the same integrations.
This may not be deduced by changing the index of the bare-lattice
initialization. We describe the construction because it enters
both the displacement bound and the moment comparison.

\subsection{The unchanged empty coefficient}

For $j=N$ use the original initial data.
For $j<N$ follow a single charged horizon-six insertion from $N$
down through the step $j+1\to j$. Use one predecessor at each
step. The one-site bound is
\qsrc{Parishes/Ames}{\dn{Ames.granule}}. In this application keep
the output at \qsrc{Parishes/Pact}{\dn{Pact.harvestR}}, lines
164--168, before the final reduction of the support exponent.
In particular \qsrc{Cardinal/Yoke}{\dn{Yoke.woke}}, lines 144--146,
and \qsrc{Cardinal/Obel}{\dn{Obel}}, lines 80--104, supply an
enlarged array $F$ with the estimate called \dn{Wage.Tip}
and an equality of evaluations for its unmarked part.
Its cover exponent is $3/16$ and the penalty on flagged
entries is $\dn{taxK}(4)$. Inflation of the budget here preserves
the radius and threshold.

Project every entry onto the coefficient with no auxiliary
markers, keeping its address. In the source this projection
is \qsrc{MassiveQCD/Plate/Pepper}{\dn{faultK}}.
The scalar coefficient is the empty component by
\qsrc{MassiveQCD/Cupola/Left}{\dn{revive}}.
The weighted sum can only decrease by
\qsrc{MassiveQCD/Cupola/Foil}{\dn{Well.pin}} at the empty set.
The support statement follows from
\qsrc{MassiveQCD/Cupola/Swipe}{\dn{pennied}} at the empty set.
A forbidden entry is still zero, measurability and local
dependence are preserved by the projection, and taking the
empty coefficient in
\qsrc{MassiveQCD/Plate/Payer}{\dn{pantry}} gives gauge covariance.
These give the three required conditions for
\qsrc{MassiveQCD/Plate/Beam}{\dn{Pill}}.
The equality of evaluations gives the original unmarked
density at this step. Now use
\qsrc{Parishes/Rebates}{\dn{stock_native}} in
\qsrc{Parishes/Across}{\dn{across}} with the desired new
one-site input. The first, auxiliary, insertion has left
no factor in this calculation.

\subsection{Keeping the leading coefficient}

For one pair and three disjoint pairs, let $q=1,3$ respectively.
In the smallest allowed weight, $6q$, all charges together
require $2q$ spin letters. No derivative or gauge letter can
be present. At zero derivative the algebra map implementing
the microscopic section is the site map by
\qsrc{Massive/Lining/Wrist}{\dn{Wrist}} and
\qsrc{Massive/Lining/Ronde}{\dn{Ronde}}. Hence its action on
the product of three pairs is the actual ordered product.
Use a fixed basis for this finite space.

Let $u_i$ be the vector of the corresponding lowest-weight
coefficients. The one-site estimate at its ordinary tolerance
provides the bound on the remainder in terms of $u_i$.
Apply the coefficient comparison to that same input at a
smaller tolerance. In
\qsrc{Differ/Autumn}{\dn{Autumn}}, lines 50--54, only the last
two inequalities depend on the requested tolerance.
In \qsrc{Parishes/BudgetH}{\dn{BudgetH}}, lines 37--45,
the variable term is bounded by $C_L\exp(-B_i^*/16)$.
In \qsrc{Parishes/ArchC}{\dn{ArchC}}, lines 36--52, divide by
the allowed local size. The terms involving the flag penalty
and varying test radii are bounded by fixed powers of $W_*$ times
$\exp(-c B_i^*)\beta^{O(1)}$, $\beta^{-1/40+o(1)}$ and
$P_i^{-3\theta/16}$. The first two comparisons use
\qsrc{QCD/Purse/Board}{\dn{Board}}, line 48, and
\qsrc{QCD/Tax/Tall}{\dn{Tall}}, lines 38--39.
The relief factor is $P_i^{-1/3}$. Thus for a fixed sufficiently
small $\eta>0$ the two varying errors in the coefficient bound
can be taken of relative size $C_L P_i^{-\eta}$. There is no
change of stride when doing this. The same number $2q$ of
spin weights occurs on both sides, adjacent weights are
comparable, and $w_i$ is bounded below. In unweighted coordinates
\[
  \|u_i-L^{-3q}w_i^{2q}u_{i+1}\|
       \le C_L P_i^{-\eta}L^{-3q}w_i^{2q}\|u_{i+1}\|.
\]
For the order adjusted by the fixed basis constants it is enough
to decrease $\eta$. Multiplication over $j\le W_*^2$ steps costs
a relative error bounded by
$\exp(C_L W_*^2\max_{i<k}P_i^{-\eta})-1=o_{\log}(1)$.
A fixed loss per step on this interval would not have sufficed.

Consequently the absolute terminal sum from one such inserted
site is bounded by $C a_j^{3q}\prod_{i<j} w_i^{2q}$.
The same bound holds with an exponential weight in the distance
to the ancestor, measured in units of $1+B_0^*$. Indeed every
remaining support contains that ancestor, and its diameter is
at most $(2B_0^*+1)$ times its cover number up to a fixed factor.
Retain a small part of the exponential in the support estimate
for this purpose. For three pairs, decrease the retained exponent
so that the sum of three distances is allowed. At identity no
flagged term is present. Fixed-axis averaging and the plane
replacement in Appendix~\ref{a:plane} now give
\[
    \frac{\|C^{[j]}\|_\pi^2}{D_j^{\rm sc}}=1+o_{\log}(1).
\]
Here the sum over insertion sites gives $a_j^{-4}$ per terminal
site, and hence $a_j^{-4}a_j^3\prod_{i<j}w_i^2=D_j^{\rm sc}$.
The error is uniform up to $j=k$ after the period limit.

\subsection{Why six letters suffice}

At a level-$k$ site $y$ insert the three pseudoscalars with
flavor pairs $12,34,56$. At fixed history their six-letter
coefficient is the product of three copies of
$C^{[k]}_y C^{[k]*}_y\Gamma$. There is no internal contraction
between different flavors. The normalized tensor after integration
and division by $(D_k^{\rm sc})^3$ is therefore the expectation
of the tensor cube of $V_yV_y^*\Gamma$. Contract each pair
separately. This gives a cube of a trace, rather than a trace
of a cube. At exceptional zeros of the spin determinant the
adjugate tensor with these three contractions is nonnegative,
so discarding such a term can only lower the bound.

For the site contraction remove $\Gamma$ and identify the two
terminal positions in each pair. The distance weight just proved
gives $\Ex F_y^6\le C a^{12}$. For the plane contraction each
of the three normalized pairs gives an additional factor
$S^{-4}$. It follows that
$\Ex\|\Pi^*V_y\|_{\HS}^6\le C a^{12}S^{-12}$.
The corresponding column of $M$ has a deterministic majorant
with sum $a^2$. The triangle inequality in $L^6$ gives exactly
the two bounds for $E_y$ and $F_y$ used in Section~\ref{s:deep}.

For example, after the weighted Cauchy inequality the term with
$E_y^2F_y^2$ has expectation at most
$\|E_y\|_2\|E_y\|_6\|F_y\|_6^2$.
The sum of the first factor is at most
$S^2a^{-2}o_{\log}(1)$ because there are $S^4 a^{-4}$
possible sites. The product of the other factors is at most
$Ca^6/S^2$. This gives the cancellation of $S^4$ and the
small error even after paying $(1+B_0^*)^4a^{-4}$.

\section{Producing the two signed sources}\label{a:starts}

This is the step that distinguishes a small covariance
of the scalar trace from a small variance of the entire
matrix on the plane.

\subsection{The coefficient with two flavor changes}

Write $T_0=\diag(t_i)$ and
$P=uE_{12}/(t_1-t_2)+vE_{34}/(t_3-t_4)$.
The changes $\psi\mapsto(1+P)\psi$ and
$\bar\psi\mapsto\bar\psi(1-P)$ have Berezin Jacobian one.
Because the two matrix units annihilate themselves and each
other, $(1-P)T_0(1+P)=T_0+uE_{12}+vE_{34}$.
Let $\mathsf X,\mathsf Y$ be the even first derivations.
Their product extracts $uv$. Denote the actual density at
any stop by $\sum_{n\ge0}F_nz^n$.
At the bare step, and hence by linear flavor-blind transport
at all steps,
\[
  \mathsf X F_0=\mathsf Y F_0=0,\qquad
  \mathsf X\mathsf Y F_1=0.
\]
The three coefficients
$\mathsf X F_1,\mathsf Y F_1,\mathsf X\mathsf Y F_2$
are precisely the two one-source insertions and one joint
insertion. They have signs $-,-,+$ in the order
$\bar\psi\psi$. The mixed entry keeps all the products
already present in the density. A scalar analytic factor
multiplying the whole family changes all three coefficients
by the same constant because of the vanishing identities.

At a fixed history the perturbed quadratic is triangular in
each of the two indicated flavor blocks. Its determinant is
unchanged. The off-diagonal entry of the terminal negative
quadratic is $\dot K$ in both blocks. Adding the opposite local
scalar with coefficient $d_*$ to each insertion at $k$ changes
this entry to
\[
             D_*=\dot K-d_*C^{[k]}\Gamma C^{[k]*}\Gamma .
\]
The four different flavors rule out a contraction between
these two blocks. Their coefficient in degree four is exactly
the tensor product of the two entries. Use the reverse spin
order and conjugate by $\Gamma$ on the second pair. Contract
the internal terminal index, then the external plane. The result
is $\Ex\Tr(\Pi^*D_*D_*^*\Pi)/12$. If a finite matched coefficient
is complex, use its conjugate on the adjoint pair. Alternatively
keep separate matches and make the common real replacement after
the estimate, as below. Every equality extends by the clearing
rule of Appendix~\ref{a:plane}.

\subsection{What actually has to be propagated}

We record explicitly the product accounting in the unmarked
expansion of \qsrc{Massive/Struck/Charts}{\dn{Charts.Code}},
\qsrc{VMarker/Chords}{\dn{Chords.Harness}} and
\qsrc{QCD/Kites/Term}{\dn{Term.scoreV}}.
Suppressing an overall scalar, at the intermediate level $k$
write it as
\[
         E \exp(zA+z^2 J+\cdots)(H+zH_1+z^2H_2+\cdots).
\]
Here $E$ is the unperturbed regular exponential. $H$ is the
sum over compatible unperturbed flagged entries. The coefficient
$A$ contains the regular terms of degree one, $J$ those of
degree two. The symbol $H_1$ means the compatible sum with
one first-order flagged entry, called a prime in the source.
The term $H_2$ contains one second-order flagged entry or
two distinct compatible primes, counted without order.
These letters are local to this expansion.

Each unperturbed entry is flavor invariant by
\qsrc{QCD/Disc/Nexus}{\dn{Nexus}}, lines 27--31,
\qsrc{QCD/Villa/Glow}{\dn{Glow}}, lines 19--23, and
\qsrc{QCD/Door/Stoke}{\dn{Stoke}}, lines 39--46, taking
the identity permutations. Complexifying their infinitesimal
actions gives both derivations. The positive-order entries
need only the separate flavor phases. This weaker symmetry
is provided by \qsrc{Massive/Pith/Monitor}{\dn{Monitor}}
and \qsrc{Massive/Filament/Felt}{\dn{Felt}}.
Write differentiated entries using subscripts $X,Y$.
From $\mathsf X\mathsf Y F_1=0$ we obtain
\begin{equation}\label{e:neutral}
                         A_{XY}H+H_{1,XY}=0 .
\end{equation}
This holds for the sum, without being imposed on each local
term. Expanding $\mathsf X\mathsf Y F_2$ gives three groups.
\begin{enumerate}
\item Two marked positions. The regular contributions are
$A_X A_Y H+A_X H_{1,Y}+A_Y H_{1,X}$. There is also the
compatible sum with the two derivations on an ordered pair
of distinct primes.
\item One position carrying both charges. This contains
$J_{XY} H$ and the single second-order flagged entry with
both derivations.
\item Both derivations on one first-order entry and neither on
the other. The untouched regular contribution vanishes by
$A$ times \eqref{e:neutral}. What remains is
\[
 A_{XY} H_1+
     \sum_{\text{ordered compatible primes }p,p'}
         p_{XY}p'\prod_{\text{other entries}} h_{\rm old}.
\]
\end{enumerate}

In group 3 the untouched entry is flagged. Propagate this
group by the value bound with a spare factor $T_*^{-1/16}$
from the flag penalty. At the terminal identity, write a
coefficient as its connected part plus products over proper
subsets by taking the logarithm with nilpotent auxiliary
variables. This is just the identity for a two-variable
polynomial with constant one. In degree four the only possible
disconnected term is a scalar from the neutral entry times the
whole doubly charged entry. Include every subset for each
chosen pair of labels. The neutral singleton then has no
dependence on the designated position of the charged singleton.
Sum that position first. Equation~\eqref{e:neutral} makes the
result zero, even after the linear transfer. In particular
this term is removed before discarding any entries. The connected
term has an exponential bound on the diameter of its support,
so after summation only one free volume remains. This is
cancelled by the normalized plane factors. The extra flag penalty
beats the value losses bounded in Appendix~\ref{a:merge}.

\subsection{Quantitative starting sizes}

Restore the original $z$ in each coefficient, absorbing the
inverse powers of the dial and chart, which are at most one.
Put $M=p_N\dn{creditsY}(k)$ and let
$\sigma_k=\sqrt{M/(\epsilon_k\chi_k)}$.
The \dn{sale}, \dn{shines} and \dn{slate} bounds in
\qsrc{VMarker/Chords}{\dn{Chords}} give sizes $O(M)$ for
the first-order terms and $O(\sigma_k M)$ for the
second-order terms, including the spin weights.
From Appendix~\ref{a:scheme},
\[
 M\le 256^k a f_0^2 Q,\qquad
 \sigma_k M\le C M^{3/2}/\sqrt{\chi_k}.
\]
Since $h=Q/c$, $Q\asymp\chi_0/f_0^2$ and
$\chi_k\asymp\chi_0=\beta^{-1+o(1)}$, the two bounds are,
up to the allowed total power loss, $ha$ and
$h^2\beta a^{3/2}$. Fixed powers of $f_0$ and $\beta$
are $a^{-o(1)}$ on this long interval. In particular the
higher coefficient is not being assigned the square of the
price of a first-order insertion.

For the localization of a derivative of a vertex, distribute
an entry without a designated center equally among its sites.
Each monomial derivative replaces one letter. There are at most
144 letters per site. The number of affected letters on
$n$ covering boxes is $O((1+B_k^*)^4 n)$. The product of two
derivatives has the square of this cost, and preserves the
spin degree. With the cover cutoff of Appendix~\ref{a:merge}
this costs only fixed polynomial factors. Summing the two
charges over the whole translated centered cell preserves the
axis symmetries with the spin seam included. No unmarked
average has been divided into independent gauge averages.

\section{Bounds when two insertions meet}\label{a:merge}

Here the local signed average, rather than a sum of absolute
errors taken before averaging, is indispensable. We detail how
the relevant subset enters the one-step estimates.

\subsection{Weights and two truncations}

The absolute sums over regular entries are those of
\qsrc{QCD/Stew/Stocks}{\dn{Stocks}}, lines 14--25.
Those over the hard entries are
\qsrc{QCD/Kites/Alone}{\dn{Alone}}, lines 14--15,
and \qsrc{QCD/Loom/Nap}{\dn{Nap}}, lines 15--18.
A hard entry contains at least one flag. The cover number bounds
both the diameter in units of $1+B_i^*$ and the number of sites
in units of $(1+B_i^*)^4$. On the first $k$ steps write $T_i$
for the single flag penalty, $r_i$ for the quantity \dn{roomAt}.
The unmarked and marked bounds have the following scales.
\[
 \log T_i\asymp P_i^{1/3},\qquad
 r_i=\beta^{-1+o(1)},\qquad
 \log(\text{inverse one-step value allowance})
                         =O_L((1+\log\log\beta)^2).
\]
The bound at $i=0$ and those at positive $i$ use the same fixed
initial stage. The support exponent and penalty refer to the
weight in the sum of absolute coefficients, so increasing them
makes the hypothesis stronger.

First separate all marked regular entries of cover number
greater than $H_*$ and all marked hard entries. Do not truncate
the unmarked measure. For each product difference designate the
first discarded entry, keeping the other entries at their actual
values. In the value estimate decrease the regular exponent
from $1/8$ to $1/32$. Even after the fixed powers of cover
number from the derivatives this saves at least
$\exp(-H_*/32)$ for sufficiently large $\beta$. A marked hard
entry can instead retain a saving $T_i^{-1/16}$.
For a literal site first keep its canonical ball on the healthy
event. The complementary part is handled as a hard event below.

Use the value transfer in
\qsrc{Magi/Rich}{\dn{Rich.routingV}}, lines 146--171, for
discarded terms. It multiplies the bounds on the slots of
a joint coefficient, with accumulated inverse allowances at most
$\exp(C_L k(1+\log\log\beta)^2)$. The factor from summing positions,
after cancelling volume, is at most $a^{-8}$ times a fixed
power of $W_*$. This last assertion follows from the connected
terminal support bound below. In the neutral case use the
cancellation of Appendix~\ref{a:starts} first. By
\eqref{e:sep} the resulting bound is $O_D(a^D)$ for each fixed $D$.
This also bounds the error in the one-position averaged test.
There are at most $k+1$ possible exit scales for an additional
truncation, which leaves this conclusion unchanged.

For retained supports the derivatives needed at horizon six
are among the original derivatives of the unmarked regular
coefficient. The initial order and direction power were chosen
for this purpose. Derivation in flavor commutes with link
derivation. If the center changes from $o$ to $o'$ in a
direction test of power $p$, first divide that direction by
$(1+\mathrm{dist}(o,o'))^p$. The triangle inequality in
multiplicative form shows it then satisfies the old test.
Undoing this change for boundedly many derivatives costs a
fixed power of $1+\mathrm{diameter}$. On retained supports
all such factors are polynomial in $W_*,H_*$. Therefore the
full exponent $1/8$ is still available. The relevant tests
are \qsrc{MassiveQCD/Plate/Sight}{\dn{Sight}}, lines 13--55,
and \qsrc{Poised/Somni}{\dn{Somni}}, lines 27--29.

\subsection{The exceptional part of a changed gate}

At a charged regular entry $Z_e$ with support $S_e$ the
horizon-six jet sees the two spin letters at identity on a
constant spin profile. Global color symmetry forces the color
matrix to be scalar on color. Let $C_e$ be the resulting
canonical bilinear at its address. Denote the canonical ball
by $S_0$. The three terms
\[
 I_{S_e}(Z_e-C_e),\qquad I_{S_0}C_e,\qquad
                  (I_{S_e}-I_{S_0})C_e
\]
sum to the original expression. This use of $I_{S_0}$ is
required by \qsrc{Cardinal/Bequest}{\dn{Bequest}}, lines
25--26 and 45--65. A site with no flag of its own can have
a flag elsewhere in $S_0$. Thus attaching a mark only to the
entry owning a flag at that single site would not be sufficient.

Here is the reorganization for the third term. Add $S_e\cup S_0$
with the two indicated signs. Keep the old compatibility tests,
including their original supports. Join the new set with all
old occupied hard entries meeting it. If two sets have been
added, take connected components under intersection of all
the indicated sets. Each such component contains a genuine
flag and at least one old hard entry. Keep those old entries,
their coverage tests, the added marks and all signs as part of
the new index. Impose exact coverage of the flags in the
enlarged union. Unchanged hard entries must avoid that union.
Conversely unpacking the marked components gives exactly the
old entries and the selected changes of gate. No division by a
sum of hard terms is involved.

For a fixed added union $U$ its size is at most
$C(1+B_i^*)^4(H_*+81)$ per support. The projected array from
Appendix~\ref{a:literal} uses exponent $3/16$ and penalty $T_i^4$.
At exponent $40/256$ and penalty $T_i$ the total cost at a fixed
incident site is at most $T_i^{-3}$, because there is at least
one flag. Summing nonempty incident families is bounded by
$\exp(|U|T_i^{-3})-1$. For a root in an old entry, first
specify the meeting site and sum the added support through
that site. A second added support either meets the first or
is joined by a designated old entry. Summing the other choices
uses the same exponential. The reserve $3/16-40/256$ absorbs
the fixed powers of old cover numbers. The extra cost from
the new supports is at most
$\exp(C_L(H_*+1))$ times a polynomial in $W_*,H_*$. This
is dominated by the unused flag penalty. These bounds apply
also to products with a literal site. The equality of the
empty coefficients used here is an equality at each address
by \qsrc{MassiveQCD/Plate/Coined}{\dn{Correspond.governs}},
lines 11--14, and \qsrc{Cardinal/Yoke}{\dn{Yoke}}, line 146.
Old hard entries at one address cannot occur twice in a
disjoint family. This is why the stronger projected estimate
may be used before summing compatible families.

\subsection{The two slots at the separated exit}

Choose the two scalar coefficients $d_*$ by matching
the terminal labels of the two \emph{truncated} signed inputs.
The numerator is the scalar response of the truncated first
variation, and the denominator the response of the truncated
literal scalar. Both are linear in the inserted numerator.
The centered cell average commutes with all signed reflections,
so the six-weight test here has just one scalar component.
The two tests per averaged anchor have the same volume factor
$a^4$. The plane replacement gives leading readings $h$ and
$D_k^{\rm sc}(1+o_{\log}(1))$ respectively. The discarded
parts cost $O_D(a^D)$ for every fixed $D$. This proves the
constant used in Section~\ref{s:deep} with a possible additional
$O_D(a^D)$ error. One may keep the two matching constants
separate. Replacing either at the end by the real plane ratio
changes its value by $o_N(1)+O_D(a^D)$. The operator estimates
on the literal comparator and the unmarked quartic bound show
that this replacement gives a negligible change of the final
squared norm. The terminal zero label in the signed estimate
itself is exact.

Use a separation threshold $202+\max_{i\le k}(B_i^*)^2$
in native coordinates. If the two retained cells are separated
there, their descendants also obey the finer separation
requirement. Allow one label in each family in every permitted
subset. The centered parent rule of
\qsrc{Lattice/Subdivision}{\dn{Subdivision}}, lines 113--124
and 150, partitions into $L^4$ children per parent. Give each
weight $L^{-4}$. The lifted choices obey the same restriction
by \qsrc{Oars/StarFall}{\dn{StarFall}}, lines 18--26.
At a parent there are at most $L^4$ possible child positions
and a single option per child. These choices satisfy
\qsrc{MassiveQCD/Cupola/Wood}{\dn{Cupola/Wood}}, lines 18--21,
and \qsrc{Topaz/Tulip}{\dn{Tulip}}, lines 80--81. At identical
sites take the half weight for each slot if the simultaneous
launch requires it. Restore the bounded factors after
coefficient extraction.

For clarity, let $X_i$ denote a positive upper bound for
a single marked coefficient before the factor $r_i/X_i$.
Following \qsrc{Profiles/Rooks}{\dn{Rooks.grants}} and
\qsrc{Cardinal/Homage}{\dn{Homage}}, the effective price of
a charged singleton at the next step is exactly the grade-six
price, $L^{-3}y_{i+1}$. Zero is permitted. With the fixed
one-step constant $g_*$ the two inequalities of
Section~\ref{s:deep} are the bounds
\qsrc{Differ/Juris}{\dn{prizes}} and \dn{anticipates}.
For an interval of $m$ steps an ordinary bound
$(C_0L^{-3})^m X_i$ follows by substitution using the
leading coefficient estimate. For the zero terminal label,
the backward induction
\qsrc{Differ/Chirp}{\dn{Chirp}}, lines 10--19 and 34--73,
gives the stronger upper bound $L^{-13m/4}X_i$.
One must check the schedule at the larger input allowance
as well. The \dn{release_fee} inequality with
$v=L^{-13(m-1)/4}X_i$ gives
\[
               g_*(p+L^{-7/2} v)\le L^{-13m/4} X_i .
\]
This is the hypothesis on the incoming step, which would
not follow from a bound on the actual exit value alone.

For an ordinary charged insertion over $n$ steps, one can
meet the same schedule by shrinking its normalized source
at the start by
\[
       (4g_*+4)^{-1}
           (L^{-1/4}/\max(1,C_0))^n .
\]
After $m\le n$ steps, the ratio of the first term of the next
allowance to $L^{-13(m+1)/4}$ is at most $g_* /(4g_*+4)$ for
$m<n$. The second is bounded by $g_* L^{-1/4}$.
Undoing the source factor at exit yields the ordinary third
power, up to fixed factors per step. In the signed calculation
use the stronger allowance for \emph{both} families in the
same array, in
\qsrc{Differ/Spectrum}{\dn{Spectrum.seats}}, lines 230--267,
and \qsrc{HONE/Voice}{\dn{Voice.softenV}}, lines 242--278.
The selected coefficient is bilinear in the two sources,
so the two powers multiply. This proves the factor
$(a/A)^{13/2}$ at exit. Even the full remaining factor
$r_j^{-2}$ can be paid by $a^{-o(1)}$ on this long interval.

\subsection{The coefficient at a meeting}

At positive exit $j$, the failed parent test gives distance at
most $C_L W_*^2$ in the native grid. Entries with a marked hard
factor or a regular cover number above $H_*$ again satisfy the
discard bound. For what remains, the whole two-label mark
consists of the mixed regular terms and the products of the two
regular singletons, times the unmarked density. For products,
take the union of the two supports, anchored at the first one.
The product of the healthy gates is the gate of the union.
The definition in \qsrc{Lattice/Support}{\dn{Support}}, lines
49--53 and 68--73, requires a connected union of \emph{covering
balls}. Inserting $O_L(1+\mathrm{distance}/B_j^*)=O_L(W_*)$
balls suffices. Do not change the actual support or the gate.
Derivatives of a fixed order use the product rule and the center
change above. Thus the extra exponential cost is $\exp(C_LW_*)$.

Project each retained coefficient onto the required flavor
character. This projection discards the other monomials in the
absolute sum. It commutes with link differentiation, and the
unmarked density and the remaining transfer are flavor invariant.
Four letters are compulsory, so every retained projected term
has zero test through horizon six. This gives a valid single
regular remainder at exponent $1/8$ and allows the bound $A^3$.
For positions close already at $k$, use the two-input array
without any separated steps, then the same argument. The
single second-order mark uses this bound directly.

At exit zero read the unmerged output. A connected coefficient
touches both anchor positions. The support weight implies an
exponential in their separation divided by $1+B_0^*$. For
the product of singletons the shared terminal contraction site
supplies that decay by the triangle inequality. The sum over
relative positions therefore costs at most a fixed power of
$1+B_0^*$. The four-letter pairing removes the remaining volume.
This proves the volume count used both for the discarded part
and for \eqref{e:tangent}.

\section{First moments of the interpolation}\label{a:displace}

\subsection{The charged exterior derivative}

Keep the row $X_j=C^{[j]}$ and the reference operator
$\mathscr P_j$ of Section~\ref{s:deep}. At a fixed gauge
history write $K_{>j,i}$ for the negative quadratic of flavor $i$
after eliminating all higher spinors. The rightmost, barred,
derivative of the stripped density brings down the column of
$(\mathscr P_j-K_{>j,l})\psi_l$ at the indicated site.
The second derivative passes an odd column. In differentiating
a bilinear it also passes the bar. With the overall sign in
Section~\ref{s:deep} the result is the positive insertion
\[
  \bar\psi_i(\mathscr P_j-K_{>j,i})1_v\Gamma
                    (\mathscr P_j-K_{>j,l})\psi_l .
\]
There is no direct contraction because $i\ne l$.
Now use $X_j K_{>j}=KB_j$ and chirality of $\mathscr P_j$.
Summing in $v$, removing terminal chirality and taking the plane
trace gives the pairing of $Y_{j,i}$ and $Y_{j,l}$ in the
determinant-cleared expectation.
Apply the four-flavor rectangle with endpoints $i,i'$ and
$l,l'$. Its coefficient of $z^2$ divided by
$(t_i-t_{i'})(t_l-t_{l'})$ is $\|\dot Y_j\|_\pi^2$.

At a fixed argument on $|z|=1/2$ write the unmarked density
up to a nonzero scalar as
$e^{S_0+u_{\rm gauge}}\exp(S_{\rm reg})\mathcal K$.
Use \qsrc{Massive/Sharp/Core}{\dn{Core.fitting}},
lines 77--86, and
\qsrc{Massive/Struck/Bounds}{\dn{Bounds.Cheap}}.
For the regular entries of the stripped exponential the sum
of their weighted sizes $r_\lambda$ satisfies
\[
      \sum_{\lambda:o_\lambda=o}e^{n_\lambda/8}r_\lambda
                  \le C_L\chi_0
\]
at every fixed anchor $o$. Here $n_\lambda$ is the cover number.
The hard part has exponent $1/8$ with the ordinary penalty $T_j$.
An exterior derivative deleting a specified spin letter costs
$f_j^{-1}$. The regular terms with two derivatives on one
entry therefore have size $C f_j^{-2}r_\lambda$.
Terms with one derivative on each of two entries have size
$C f_j^{-2}r_\lambda r_{\lambda'}$. Their two supports meet
at the differentiated site $v$, and their covers join there.
Only a fixed sum over spin and color remains.

Keep terms of combined cover number at most $H_*$.
With $H_*=W_*^4$, the number of possible centers of a retained
entry containing $v$, the changes of direction weights and
all fixed spin moments are bounded by a fixed power of $W_*$.
The charge projection commutes with the remaining transfer.
For the discarded part use value estimates before summing over
$v$. There is a distinction from Appendix~\ref{a:merge}.
Here we start with exponent $1/8$ and flag penalty $T_j$.
The stronger bound on the unmarked array used at a fresh restart
is not required for these differentiated terms.

If both derivatives hit hard entries, these entries must coincide
by disjointness since both contain $v$. Their support and flags
are unchanged. For one regular and one hard derivative, first
specify the hard entry containing $v$. The regular entry has its
own healthy support $U$. Include every occupied hard entry meeting
$U$, retain the old tests, signs and exact flag coverage, and use
the union as the new marked place. Require every untouched hard
entry to avoid that union. This grouping is reversible. It also
applies to the conditional difference between the two regular
gates when extracting the canonical site at $v$. In the latter
case at least one incident hard entry is compulsory.

Decrease the cover exponent to $1/32$ and the penalty to
$T_j^{7/8}$. This leaves a bound $C_L T_j^{-1/8}$ per incident
site. For a regular support of cover number $n$ we have
$|U|\le C(1+B_j^*)^4 n$, so the sum over nonempty incident
collections is bounded by
\[
 C_L |U|T_j^{-1/8}\exp(C_L |U|T_j^{-1/8}).
\]
For a distinguished hard derivative sum its entry first, then
the other entries. The fixed powers of $n$ from this designation
and the exterior derivatives are absorbed by the drop in cover
exponent. The exponential displayed above costs $\exp(o(n))$
uniformly in $n$ as $\beta$ grows, so it too is absorbed even
for untruncated supports. Every new union contains $v$. Bounding
the sum rooted there gives the site estimate. This leaves an
extra saving $T_j^{-1/16}$ even with the value allowance
$T_j^{-1/64}$. No link derivatives of a hard term are needed.
For a long regular term the saving is $\exp(-H_*/32)$.
Both savings absorb the value transfer and the number $a_j^{-4}$
of positions per terminal cell for $j\le m$.

The charged singleton has no zero-letter coefficient. Its
transported two-letter coefficient is therefore connected.
There is only one volume sum. The retained allowance per site is bounded by
$C_L W_*^D\chi_0/f_0^2$. The remaining ordinary transport
costs $G_*^j a_j^3$, with $G_*$ fixed before $L$.
Reading two terminal letters on the normalized plane costs
$C/(f_0^2 S^4)$. Summing over the $S^4 a_j^{-4}$ possible
sites gives $C_L W_*^D G_*^j a_j^{-1}g$. On the circle the
Cauchy coefficient estimate costs a fixed factor. This is
\eqref{e:y}, with no choice of analytic decomposition needed
on that circle.

\subsection{Coercivity on every background}

Write $\mathbf d$ for the four signed covariant nearest-neighbor
differences on the fine grid. The reference operator
$\mathscr P_{j+1}$ is the sum of the reference kinetic term,
its correction and a common mass. The source expressions are
\qsrc{VStages/Wardpost}{\dn{Wardpost}}, line 68,
\qsrc{VStages/TotemW}{\dn{TotemW}}, line 64, and
\qsrc{QCD/Fount/Read}{\dn{Read}}, line 18.
The first term has real quadratic form at least
$\mu\|\mathbf d u\|^2$ for a fixed $\mu>0$
by \qsrc{QCD/Cedar/Wood}{\dn{Wood}}, line 35.
The other two have norm $o(1)$ on the first $m$ steps
as $\beta$ grows at fixed stride. For the correction use
\qsrc{QCD/Leaf/Tee}{\dn{Tee}}, line 25,
\qsrc{QCD/Runnel/Hover}{\dn{Hover}}, line 57, and
\qsrc{QCD/Jets/Pie}{\dn{Pie}}, lines 12--17.
For the mass use the shrinking bound of
\qsrc{VStages/MirrorW}{\dn{MirrorW}}, lines 56--60,
\qsrc{VStages/TreesW}{\dn{TreesW}}, lines 51--52, and
\qsrc{QCD/Finch/Tar}{\dn{Tar}}, lines 18--20.
An upper bound of one on that mass would not suffice.

By \qsrc{QCD/Cedar/Worth}{\dn{Worth}}, lines 83--85, for
the mean normalized as in
\qsrc{QCD/Flume/Collect}{\dn{Collect}}, line 43,
\[
 \|u\|\le\sqrt L\,\|Q_j u\|+A_L\|\mathbf d u\|,
 \qquad
 \mu\|\mathbf d u\|^2\le
 \|u\|\|\mathscr P_{j+1}^*u\|+o(1)\|u\|^2 .
\]
Apply $2xy\le\delta x^2+y^2/\delta$ to the product after
taking square roots. The second term of the first inequality
is at most $\|u\|/2+C_L\|\mathscr P_{j+1}^*u\|$
once $\beta$ is large. This proves the claimed all-link bound.
It is important that only the second term contains $C_L$.

\subsection{The sum of displacements}

The positive scalar majorant of the blocks of $Z_j$ has row
sum $L_j^{3/2}/w_j$ and column sum $L_j^{-5/2}/w_j$.
The ratio follows from summing the centered uniform boxes
in \qsrc{RG/Patch}{\dn{Patch.weight}} over residues.
The transports along the paths are unitary including their
signs. The Schur test and the length bound give, with $J_j$
the patch order,
\[
 \|Z_j\|_{\rm op}\le L_j^{-1/2}/w_j,\qquad
 \|\nabla Z_j\|_{\rm op}\le
             (J_j+3)a_j L_j^{-1/2}/w_j .
\]
A fixed geometric constant in the second estimate can be
absorbed in the constants below. Summing the resulting products
gives bounded operator norms of $R_{j,N}$ and $\nabla R$.
Indeed $J_j$ increases by at most one per step and
$\prod_{i<j} w_i^{-2}\le4^j$.

Apply the difference product rule to $B$ and substitute the
conditional means of Appendix~\ref{a:plane}. This gives exactly
\begin{equation}\label{e:telescoping}
 C\Phi^*=\sum_{j<N}
     \left(C^{[j+1]}-K B_{j+1}R_{j+1,N}\right)
                 (\nabla Z_j)^*(B_j\sh)^* .
\end{equation}
Only the two spin matrices in parentheses change when the
mass changes. The first $m$ terms after differentiation are
bounded by the estimates of Section~\ref{s:deep}. Here is the
tail bound, which does not require the stricter estimates
on the initial interval. Starting a literal pseudoscalar at
each $j$ as in Appendix~\ref{a:literal}, use the ordinary
one-step bound on two spin letters. This gives
$\|C^{[j]}\|_\pi/\sqrt{D_j^{\rm sc}}\le C G_0^j$
after taking cutoff upper limits, with the corresponding
finite side errors tending to zero in the weighted sum.
Apply the same estimate to the four-flavor rectangle on a
circle of radius $1/2$ to obtain the bound for $\dot C^{[j]}$.
The one-step relative tolerance can be taken to be at most
$1/8$ at each step. The spin weights cancel in the normalized
comparison, so $G_0$ can be fixed independently of the minimum
stride. The period error before summation costs at most
$\exp(O(s_N))/S$. These bounds apply also to the reverse shift.

After the spin scale cancels, the tail is bounded by a
constant times $\sum_{j\ge m}(J_j+3)a_j G_0^{j+1}$.
Choosing the minimum stride so large that
$\log G_0/\log L<1/4$ makes this $o(\sqrt{\chi})$ for the
specified $m$. For a varying later stride use the same lower
bound, or the stronger bound from its own minimum.

Finally consider a fixed prefix ending at level $l$. Normalize
$M_l=\sqrt{D_l^{\rm sc}}B_l$. For each fine site $y$ give the
paths ending there weights proportional to their scalar
contributions. These are probability weights by the column
sum formula. If $v_e$ is the transported unit plane at the
start of path $e$ and $\bar v_y$ the column average, the
weighted variance formula gives the deficit
$1-\|M_l\|_\pi^2$ after the normalized plane trace.
In $(\nabla M_l)M_l^*\Pi$ replace the average by $v_e$.
By Jensen and the path bound the error is at most a fixed
multiple, depending on $l$, of the square root of that deficit.
The linear displacement in the remaining term has mean zero
by the symmetry of the centered boxes. The second-order
remainder tends to zero as $S$ grows. Use the same argument
for the reverse frequency. Replacing the other interpolation
by $M_l$ is legitimate by Appendix~\ref{a:literal}.
Thus the undifferentiated displacement tends to zero after
the fixed prefix, followed by its geometric tail. This argument
uses a central plane vector throughout. It gives no operator
norm estimate tending to zero for the random displacement.

\section{Uniform bounds at a moving stopping level}\label{a:moving}

There are two distinct inverses in this calculation. The map
$\Qm_j$ on the three canonical coordinates is inverted at a
finite cutoff. The two-column derivative matrix $H$ is inverted
only after passing to a limit. The second may have isolated
zeros. We do not assume one uniform bound for all the inverses.

\subsection{The three coordinates}

At depth $N$ subtract the two bare mass multiples of the
onsite pseudoscalar when specifying the fixed stencils.
The two derivative coefficients at the bare end are
$\gamma_\mu\Gamma$ from the difference of the two spin
projectors times $\Gamma$, and $\gamma_\mu\Gamma$ from
$\Gamma$ times the reversed difference. This follows from
\qsrc{QCD/Lattice/Gamma}{\dn{Gamma}}, lines 65--70, and
\qsrc{QCD/Lattice/Stencil}{\dn{Stencil}}, lines 129--149.
The two projections on derivative slots are independent by
\qsrc{Oriole/Slate}{\dn{Slate}}, lines 22--27,
\qsrc{Oriole/Cactus}{\dn{Cactus}}, line 26, and
\qsrc{Oriole/Rhea}{\dn{Rhea}}, lines 24--28 and 76.
The subspace with the required flavor weight and the
pseudoscalar signs is generated by the three displayed labels
also before a physical quotient. See
\qsrc{Plateau/Phlox}{\dn{Phlox}} and
\qsrc{Plateau/Rock}{\dn{Rock}}.

At each stopping level the unweighted test on this subspace
uses a constant spin profile and the two linear moments.
The normalization of \qsrc{Massive/Target/Calibration}{\dn{Calibration}},
lines 45--65 and 158--171, is a test of a ratio on the full
blocked density. All three coordinates use the same isotropic
averaging. The actual field map is given on each live cutoff
by the inverse test on these coordinates. To see the uniqueness,
each canonical basis vector is carried by this map to a
representative with that test, and the finite
$\Qm_j$ is nonsingular by Section~\ref{s:disk}.
Ratios are holomorphic wherever the scalar body is nonzero.
They can be computed without any holomorphic choice of a
decomposition into supports.

\subsection{Bounds independent of the last cutoff}

Here are details on the growth conditions entering
Section~\ref{s:disk}. With the scale schedule of
\qsrc{Profiles/Holler}{\dn{Holler}}, line 63,
$\log L_j=o(s_j)$ and $j=o(s_j)$.
Include the fixed-order constants of the reference plans,
the local fees and their reciprocals in the pilot bounds
before commissioning the strides. The two inequalities needed
at cutoffs active for the fixed weight are
\[
  (G_j^2+G_j)L_j^{-1/4}\le1/32,\qquad
  G_jG_{j+1}^2 L_j^{-1/4}\le1/32 .
\]
They can be required along with the original lower bounds.
All fixed powers of these fees and of $L_j$ are then
$C_j=\exp(o(s_j))$. Moreover
$p_N R_j^\circ\le q_N/\dn{creditsY}(N)=\exp(o(s_N))$
by the upper-level allowance in
\qsrc{VStages/ExposureY}{\dn{worthy}} and the lower bounds
on the spin weights and chart. This last estimate allows
the two original mass terms to be restored after the fixed
stencils are treated.

For a fixed equation stencil, lift its coefficient at $j$
by $\Qm_j^{-1}$ and subtract this representative. The difference
has exact zero label there. At the bare end its initial bound
is at most the fixed stencil bound $C f_N^2$ plus the product
of $G_N$ and the label size of the representative.
By the reverse estimate in
\qsrc{Differ/Chirp}{\dn{Chirp}}, its own label size is at most
$S_N/(8G_N^2)$. The triangle inequality bounds the representative
size by the sum of this and the original size. The resulting
term $S_N/(8G_N)$ is absorbed on the left since $G_N\ge1$.
This gives the absolute bound $\exp(o(s_N))$ used above.
The ingredients for this subtraction are
\qsrc{Differ/Thing}{\dn{Thing}}, line 210,
\qsrc{Differ/Juris}{\dn{Juris}}, lines 164--190, and
\qsrc{Differ/Quest}{\dn{Quest}}, line 180.

For the scalar row at $j$, the summed one-sided equations give
the quadratic projections of the unmarked density, with the
same spin correction on both sides. One can first verify the
identity as a polynomial Berezin variation as in
\qsrc{Massive/PCAC/Mixed}{\dn{Mixed}}, line 47, and divide
only afterwards. At identity,
\qsrc{Massive/Glint/Air}{\dn{Air}}, line 71, gives the free
plan plus the small mass and the regular sum in the logarithm.
The proof of Appendix~\ref{a:plane} at level $j$ gives absolute
two-letter and four-letter sums bounded by $C_j$ per unit
volume. For the correction carry the adjacent complex argument
as in \qsrc{Mural/Lipid}{\dn{Lipid}}, lines 48--65, and
\qsrc{Mural/Pleats}{\dn{Pleats}}, line 121. The required
step conditions of \qsrc{Portland/District}{\dn{District}},
lines 105--115, are independent of the terminal index.

The range count must include changes of rank. By
\qsrc{Mural/Sura}{\dn{Sura}},
\qsrc{Mural/Cart}{\dn{Cart}} and
\qsrc{Mural/Enya}{\dn{Enya}}, a nonzero inherited term of
incoming rank $r$ satisfies
\[
 L\,{\rm dist}(x,y)\le 8L(r+3)+16(r+3).
\]
Since $r\le r_{\rm out}+1$, $L\ge3$ and $r_{\rm out}\ge4$,
the right side is at most $16L(r_{\rm out}+3)$.
The new terms have the prescribed local range. Consequently
the sum over internal pairs costs a fixed power of the
terminal rank, which is at most $j+14$. In the product of the
quadratic terms use the absolute row sum for the first plane
leg and the absolute column sum for the second. The connected
quartic has at most 24 orderings of the external legs. This
proves the claimed $C_j$ bound for $k_j$ on its disk.

At the common center take $j$ to be the terminal level.
Use relative spacings $a_r'=a_r/a_j$ and
$D_{j,r}'=(a_r')^{-1}\prod_{j\le i<r}w_i^2$.
The fresh pseudoscalar estimate now gives
$\|C^{[r]}\|_{\pi,j}/\sqrt{D_{j,r}'}\le C_j G_0^{r-j}$,
where the interpolation ends at $j$. For clarity, the
relative remainder after a one-site transfer in
\qsrc{Parishes/Ames}{\dn{Ames}}, lines 157--181, has
coefficient $(8\,\dn{tabC})^{-1}\le1/8$ from
\qsrc{Parishes/Tribute}{\dn{Tribute}}, line 76.
The grade-six entries have the same weight $f^2$.
Use $f_{i+1}/f_i\le2$ and $w_i\ge1/2$.
The fixed basis comparison therefore costs an absolute
factor per step after removing $L_i^{-3}w_i^2$.
The terminal estimate can have the separate factor $C_j$.
The displacement sum costs at most
\[
       C_j\sum_{r\ge j}(r+18)a'_r G_0^{r-j+1} .
\]
The lower stride makes this another $C_j$ bound. Combining
with the estimates for $K$ and $\nabla K$ at $j$ proves
$\|H_j(0)\|\le C_j$ directly.

\subsection{The recurrence and the physical subsequence}

The derivative-to-derivative and scalar-to-derivative blocks
in the change of stopping level are the corresponding blocks
of $L_j^4\Qm_j\Qm_{j+1}^{-1}$. On pure derivative input the
principal term at grade eight is $w_j^2$. The error stated in
Section~\ref{s:disk} is obtained by inserting
$S_{j+1}\le8G_{j+1}^2Y_{j+1}$ in the one-step derivative
estimate. The two powers of $f_{j+1}/f_j$ restore the units
of the two spin letters. On scalar input the total size costs
at most a fixed multiple of $1+G_jL_j$. For the difference
with zero label at $j+1$, one more step of
\qsrc{Differ/Quest}{\dn{starward}} costs
$L_j^{-9/2}S_{j+1}$. Undoing the engineering scaling gives
the error $T_j$ of Section~\ref{s:disk}.
This difference is holomorphic as a difference of actual
analytic blocks.

For $\Delta F=F(z)-F(0)$ the inhomogeneous part after
$M_j(z)\Delta H_{j+1}$ is precisely
\[
 (\Delta M_j)H_{j+1}(0)+(\Delta N_j) k_{j+1}(0)
        +N_j(z)\Delta k_{j+1}+\Delta T_j .
\]
The first three terms have bounds $C_j e^{-s_j}$ and the
last $\exp(-s_j-(s_N-s_{j+1})/4+o(s_N))$.
Here $s_{j+1}/s_j\to1$ and the error in replacing $s_{j+1}$
by $s_j$ is sublinear. This proves the claimed summability
uniformly in $N$.

Finally \qsrc{Oriole/Awn}{\dn{Awn}}, lines 142--148,
and \qsrc{Differ/Angled}{\dn{Angled}}, line 236, use the
same terminal ratio test, called \dn{Tally} in the source.
At a fixed sufficiently late test mesh the stencil and filtered
supports miss the point detector. Use the vanishing separated
error of \qsrc{Shade/Gains}{\dn{Gains}}, line 31, with the
powers in Section~\ref{s:disk}.
\qsrc{Shade/Reeds}{\dn{Reeds}}, lines 35--47, passes the
matched readings to the limit. The exact bare equation is
zero against this detector by \qsrc{Massive/PCAC/Bead}{\dn{Bead}}
and \qsrc{Massive/PCAC/Bare}{\dn{Bare}}.
Take the cutoff limit before shrinking the mesh in the
detector argument of \qsrc{Shade/Aster}{\dn{Aster}}, lines
33--54. The derivative blades have image on the density
line by \qsrc{Plateau/Hero}{\dn{Hero}}. Their sum is the
actual divergence by \qsrc{Plateau/Tow}{\dn{Tow}},
lines 33--54, and \qsrc{Affina/Pearls}{\dn{Pearls}},
lines 21--62. Since the density is nonzero, a nonzero
reflected detector suffices to obtain \eqref{e:actual}.
This is the precise point at which the equations of the
original field calibration enter the comparison.

\section*{Verification and availability}

The verification package \cite{verification} contains the Lean
sources and generators, exact Python calculations, replay
instructions and records of the kernel checks. Zenodo lists it
at \portal. The files are restricted and may be requested from
the author. The software is available under the MIT license.
The external proof sources must be obtained separately.
No new simulations or experimental data were used.

The formal calculation checks the conditional implications
identified in Section~\ref{s:checks}, including a comparison
with the actual loss of the archived target. It does not
replace the analytical argument of Sections~\ref{s:equations}--\ref{s:reach}
and Appendices~\ref{a:scheme}--\ref{a:moving}.

\section*{Use of AI}

OpenAI Codex (GPT-6) assisted in developing the arguments,
searching the literature, writing the Lean and Python code,
checking calculations and preparing the manuscript. The text
was primarily AI-generated. A separate AI review of the
analytical argument identified corrections incorporated here.


\begin{thebibliography}{9}
\setlength{\itemsep}{3pt}

\bibitem{archive} OpenAI,
\href{https://github.com/yang-mills-group/OpenAI-QCD-20261104/tree/53f81cafe5cb9cd18cd0d5b49b8364cce50a0fe7}{Massive six-flavor QCD construction in Lean},
archived by the Yang--Mills Group, submitted 4 November 2026,
revision \smalln{53f81ca}.
See in particular
\qsrc{Massive/Target/Physics}{\smalln{Massive/Target/Physics}},
\qsrc{Massive/Target/Statement}{\smalln{Massive/Target/Statement}}
and \qsrc{Plata/Massive}{\smalln{interacting_six}}.

\bibitem{combined} OpenAI,
\href{https://github.com/yang-mills-group/OpenAI-informal-20261115}{\emph{Continuum Yang--Mills theory}},
combined manuscript received 15 November 2026.
See Part VI, especially \MSlink{875}{Eqs.~(108.12)--(108.19)}.
The SHA-256 digest of the 1,147-page copy starts with \smalln{1b010c933d7fa42a}.

\bibitem{group} Yang--Mills Group,
\reviewlink{docs/assessment-1.pdf}{\emph{OpenAI massive QCD: assessment}},
25 November 2026, Section 4 and renormalization appendix.
See also the
\reviewlink{docs/assessment.md}{discussion of the two prescriptions},
\reviewlink{docs/mass-current-normalization.md}{supplement on current and mass normalization}
and \reviewlink{checks/AcceptanceSpec.lean}{formal witness specification},
revision \smalln{9b29718}.

\bibitem{review} Yang--Mills Group,
\reviewlink{docs/informal-part-VI-review-r02.pdf}{\emph{The QCD construction: detailed review}},
Part VI analytic audit, revision 0.2, 15 November 2026,
pp.~1, 8 and 12. The document identifies a different, 1,149-page
source for the review.

\bibitem{bhatt}
T.~Bhattacharya, R.~Gupta, W.~Lee, S.~R.~Sharpe and J.~M.~S.~Wu,
\href{https://arxiv.org/abs/hep-lat/0511014}{Improved bilinears in lattice QCD with non-degenerate quarks},
arXiv:hep-lat/0511014 (2005).

\bibitem{divitiis}
G.~M.~de Divitiis, P.~Fritzsch, J.~Heitger, C.~C.~K\"oster,
S.~Kuberski and A.~Vladikas,
\href{https://arxiv.org/abs/1906.03445}{Non-perturbative determination of improvement coefficients
$b_m$ and $b_A-b_P$ and normalisation factor $Z_m Z_P/Z_A$ with
$N_f=3$ Wilson fermions}, arXiv:1906.03445 (2019).

\bibitem{verification}
L.~Buttigan, Verification software for \emph{Comparing two quark-mass
fits in six-flavor Wilson QCD}, version 1.0.0, Zenodo (2026), \portal.
\end{thebibliography}
\end{document}